\PassOptionsToPackage{expansion=false}{microtype}
\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,needspace}
\usepackage{mathrsfs,tikz-cd,booktabs}
\definecolor{JXRevision}{HTML}{164DB6}
\newcommand{\JXedit}{\color{JXRevision}}
\definecolor{ESRevision}{HTML}{BA1246}
\newcommand{\ESedit}{\color{ESRevision}}
\colorlet{JXRevision}{black}
\colorlet{ESRevision}{black}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}

\makeatletter
\renewcommand{\part}{\@startsection{part}{0}{\z@}%
  {1.5\linespacing \@plus .4\linespacing}{.55\linespacing}%
  {\normalfont\large\bfseries\centering}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\G}{\mathbb G}
\newcommand{\pib}{\overline\pi}

\newcommand{\Gal}{\operatorname{Gal}}
\title[Eventual stability and dynamical Manin--Mumford]{Eventual stability and dynamical Manin--Mumford}
\author{Zheng Zhu}
\address{Department of Mathematics and Statistics, University of Calgary, Calgary, Alberta, Canada}
\address{Pacific Institute for the Mathematical Sciences, Vancouver, British Columbia, Canada}
\email{zheng.zhu2@ucalgary.ca}
\hypersetup{pdftitle={Eventual stability and dynamical Manin--Mumford},
 pdfauthor={Zheng Zhu},bookmarksnumbered=true}
\date{}
\begin{document}
\begin{abstract}
We establish a connection between eventual stability and dynamical
Manin--Mumford. Starting from the wandering diagonal of Ghioca,
Tucker and Zhang, we show that eventual stability can fail even
at a rational point with Zariski-dense forward orbit.
Zhang and Yang \cite{ZY} gave counterexamples to the Ghioca--Tucker
conjecture and, over a point, to two conjectures of DeMarco and
Mavraki. Our independent counterexamples include a degree-five
endomorphism of $\PP^4$ over $\Q$ and non-isotrivial families
in which the gap between the relative special dimension and the
Green rank is unbounded. We propose new formulations of dynamical Manin--Mumford
and prove a Green rank criterion for the density of preperiodic
points in a class of polynomial extensions.
\end{abstract}
\maketitle

\part{From eventual stability to dynamical Manin--Mumford}\label{part:ideas}

\section{Introduction}\label{sec:intro}

{\ESedit Can a rational point have a Zariski-dense forward orbit while
the number of Galois orbits in its $n$th inverse image grows
without bound? Jones and Levy \cite[Conjecture~1.2(1)]{JL} on
$\PP^1$ and Benedetto et al.\ \cite[Conjecture~19.9]{trends}
on $\PP^N$ conjectured eventual stability for every nonperiodic
rational point of an endomorphism of degree greater than one
over a number field. In the counterexample of Tucker and Zhu
\cite{TZ} the point reaches a fixed point in one step.
We construct a rational point in $\PP^3$ with dense forward orbit and
exactly $n+1$ Galois orbits in its reduced $n$th inverse fiber.

Let $V$ be a proper irreducible subvariety of projective space
with a smooth rational point $P$. Counting multiplicities, each inverse image of
$V$ has at most as many components as the corresponding inverse
image of $P$. Suppose $g,h$ are commuting endomorphisms
of degree greater than one with $h(V)=V$. Passing from $g$ to
$g\circ h$ preserves the forward images of $V$, while each
pullback by $h$ contributes a residual cycle.

If $V$ contains a point with dense orbit under $g\circ h$, it
must wander. Yet the periodic points of $h$ on $V$ give a dense
set of points with \emph{finite} orbit under $g\circ h$. This
led us to the wandering diagonal in the counterexample of Ghioca,
Tucker and Zhang \cite{GTZ} to dynamical Manin--Mumford.}

\subsection*{The arithmetic of the inverse images}
Let $K$ be a number field and $f:\PP^N\to\PP^N$ an endomorphism
of algebraic degree $d>1$ over $K$. For a $K$-irreducible
subvariety $V$, count the distinct $K$-irreducible components
$V_i$ of the inverse image with their multiplicities,
\[
 (f^n)^*[V]=\sum_i m_i[V_i],\qquad
 N_n(f,V;K)=\sum_i m_i.
\]
{\ESedit For a point with reduced inverse fibers, $N_n$ counts Galois
orbits. Write $N_n^{\rm geom}(f,V)$ for the count over
$\overline K$. Boundedness of these sequences defines
\emph{eventual stability} over $K$ and \emph{geometric eventual
stability}, respectively \cite[Definition~19.8]{trends}.} A subvariety, possibly
a point, is \emph{preperiodic} if its forward orbit is finite and
\emph{wandering} otherwise. Density will mean Zariski density
unless a topology is specified.

\begin{theorem}\label{intropair}
Over $K=\Q(i)$ there are commuting endomorphisms $F,G$ of
$\PP^3$ of degree $25$ with the same canonical height and a
point $P=[2:1:6:3]$ whose forward orbit is dense for both maps.
All inverse fibers of $P$ are reduced. On the smooth quadric
$S=\{X_1Y_2=X_2Y_1\}$ through $P$ the counts are as follows for $n\ge1$.
\[
\begin{array}{@{}cccc@{}}
 \toprule
 \text{Map} &N_n(\,\cdot\,,P;K)&N_n(\,\cdot\,,S;K)&N_n^{\rm geom}(\,\cdot\,,S)\\ \midrule
 F&1&1&1\\
 G&n+1&n+1&(5^n+1)/2\\
 \bottomrule
\end{array}
\]
The quadric contains a dense set of common preperiodic points.
\end{theorem}

{\ESedit The orbit of $P$ lies in the union of the forward images of
$S$, so this union is dense for each map. For $G$ the point
already answers \cite[Question~19.10(a)]{trends} negatively.
The quadric answers both parts (a) and (b) negatively, with
linear growth over $K$ and exponential growth over $\overline K$.
The comparison with $F$ shows that even the degree, the initial
point and the canonical height on all algebraic points together
do not determine eventual stability. Theorem~\ref{main} gives
the general count and Corollary~\ref{rational} gives examples
over $\Q$.}

\subsection*{Where the preperiodic points come from}
{\ESedit A single auxiliary endomorphism preserves $S$ and commutes
with both $F$ and $G$. Its periodic points on $S$ explain the
density in Theorem~\ref{intropair}. Ghioca and Tucker
\cite[Conjecture~1.2]{GT} proposed that a commuting endomorphism
should always account for such density, allowing passage to an
iterate and a periodic ambient subvariety.}

Zhang and Yang \cite[Theorem~1.1]{ZY} gave a counterexample
on a smooth quadric surface in $\PP^4$ for an endomorphism of
degree five over $\Q(i)$. Their surface maps into an invariant
hyperplane in one step. In our degree-five example over $\Q$,
a plane contains a rational point whose orbit is dense in
$\PP^4$. We also determine all endomorphisms of degree greater
than one commuting with any positive iterate of our map
(Proposition~\ref{central} and Theorem~\ref{skew}).

\begin{theorem}\label{introplane}
There is an endomorphism $H_{\Q}$ of $\PP^4$ of degree five over
$\Q$ and a flag consisting of a rational point $A$, a plane
$\Lambda$ and a quadric $Z_{\Q}$ such that
\[
 A\in\Lambda\subset Z_{\Q},\qquad
 N_n(H_{\Q},A;\Q)=N_n(H_{\Q},\Lambda;\Q)=n+1,\qquad
 N_n(H_{\Q},Z_{\Q};\Q)=1.
\]
The orbit of $A$ is dense and its inverse fibers are reduced.
The plane contains a dense set of preperiodic points.
Every endomorphism of $\PP^4_{\C}$ of degree greater than one
commuting with a positive iterate of $H_{\Q}$ has a common
iterate with $H_{\Q}$. In particular, $\Lambda$ is not
dynamically special in the sense of Ghioca and Tucker.
\end{theorem}

{\ESedit The forward images of $\Lambda$ contain the orbit of $A$, so
no proper periodic subvariety contains $\Lambda$. An auxiliary
endomorphism as in the conjecture would have to act on $\PP^4$.
By the common iterate assertion, preperiodicity of $\Lambda$
under this map would imply its preperiodicity under $H_{\Q}$.

The plane is a cone over a line in $\PP^3$. Projection from the
vertex intertwines the two systems, and a commuting endomorphism
downstairs preserves the line. Over each preperiodic point of the
line, preperiodic points are dense in the fiber. This explains
the density on $\Lambda$ even though the symmetry that preserves
the line does not lift (Section~\ref{sec:projection}).}

\subsection*{A discrepancy in families}
For a family of endomorphisms $\Phi$ of projective space over
a complex base, DeMarco and Mavraki \cite{DM} compare the
Green rank of a family of subvarieties $\mathcal X$ with
the least relative dimension $r_{\Phi,\mathcal X}$ of a special
family containing it. The rank measures how many powers of the
fibered Green current remain nonzero on $\mathcal X$. Specialness
is tested over the algebraic closure of the function field of the
base. Over a point, Zhang and Yang \cite[Corollary~5.1]{ZY}
showed that their surface has relative special dimension three,
giving counterexamples to both conjectures discussed below.
Over a curve we obtain non-isotrivial families in which the
Green rank stays equal to two while the relative special
dimension grows without bound.

\begin{theorem}\label{introfamily}
For each $m\ge1$ there is a non-isotrivial family $\Phi$ on
$\PP^{2m+2}$ of degree $5^m$ over $S=\G_m$ and a family of
lines $\mathcal L$ whose total space contains dense preperiodic
points and whose generic line has no preperiodic point over
$\overline{\C(t)}$.
One has
\[
 \operatorname{rank}_{\Phi}(\mathcal L)=2,\qquad
 r_{\Phi,\mathcal L}=2m+2.
\]
\end{theorem}

The total space of $\mathcal L$ has dimension two. Thus even
the inequality $r_{\Phi,\mathcal L}\le\dim\mathcal L$ predicted
by \cite[Conjecture~1.3]{DM} fails, as does the equality with
the Green rank predicted by \cite[Conjecture~1.1]{DM}.

{\ESedit Over $\overline{\C(t)}$ the line lies in a plane with dense
preperiodic points. The line has none, so the least dimension
of an irreducible variety containing the line and having dense
preperiodic points is two, exactly the Green rank.}

\subsection*{Two ways to recognize the plane}
The example suggests a general upper bound. Let $\mathcal X$
be an irreducible closed family in $S\times\PP^N$, flat and
dominant over a smooth irreducible complex base $S$. Over
$\overline{\C(S)}$, fix one component of the generic fiber.
Write $r_{\rm pp}(\mathcal X)$ for the least dimension of an
irreducible variety containing this component and having dense
preperiodic points. In Part~\ref{part:questions} we prove
\[
 \dim_S\mathcal X\le\operatorname{rank}_{\Phi}(\mathcal X)
 \le r_{\rm pp}(\mathcal X)\le r_{\Phi,\mathcal X}.
\]
The middle inequality comes from an intersection estimate on
the graphs of the iterates (Proposition~\ref{genericrank}).
Question~\ref{ppq} asks whether equality characterizes density
of preperiodic points in the total space.

{\ESedit Projection from the vertex gives a second way to recognize the plane.
Starting with a line preserved by a commuting map, we obtain
the plane by taking an inverse image on the graph of the
projection and then mapping it to projective space. We call
the varieties generated by such operations \emph{equivariantly
special} (Definition~\ref{eqclass}). We prove that they contain
dense preperiodic points and conjecture the converse
(Conjecture~\ref{absoluteeq}). Minimizing over this class gives
a second criterion for density in families, proposed in
Conjecture~\ref{relativeeq}.}

{\JXedit For split maps of common degree on $(\PP^1)^k$ with
non-exceptional coordinate maps, the theorem of Ghioca, Nguyen
and Ye \cite[Theorem~1.1]{GNY} implies that equivariant
specialness coincides with preperiodicity. The relative theorem
of Ji and Xie \cite[Theorem~1.4]{JX} thus verifies both proposed
criteria in this setting (Corollary~\ref{splitcomparison}).
Here the two minima agree
with the special dimension of DeMarco and Mavraki. For the
moving line of Theorem~\ref{introfamily}, semiconjugacy gives
an equivariantly special plane and both minima are two, while
the special dimension of DeMarco and Mavraki is $2m+2$.}

{\JXedit Density on the plane leaves open the question of density
on the moving line. The line selects just one point in each fiber of the
projection $[W:z]\mapsto[W]$. When does this choice give
preperiodic points for a dense set of pairs of parameters and
directions? In our example an elliptic curve parametrizes the
directions. The following result allows an abelian scheme.}

\begin{theorem}\label{introcriterion}
Let $H_s[W:z]=[B_s(W):p_s(W,z)]$ be a family of endomorphisms
of degree $d>1$, with $p_s$ monic in $z$. Let $\mathcal U$ be
an irreducible closed family, flat and dominant over the base,
projecting to a family of directions of relative dimension $h$.
Suppose these directions admit a generically finite parametrization
by an abelian scheme identifying preperiodic directions with torsion
and pulling the directional Green current back to a positive multiple
of the Betti form, as in \eqref{eq:directiondata}. Then
\[
 \mathcal U\text{ has dense preperiodic points}
 \quad\Longleftrightarrow\quad
 \operatorname{rank}_{\Psi}(\mathcal U)=r_{\rm pp}(\mathcal U),
\]
where $\Psi$ denotes the family of the $H_s$.
\end{theorem}

{\ESedit At rank $h$, every preperiodic point in a suitable dense open
lies on a subvariety of preperiodic points dominating the base.
At rank $h+1$, preperiodic points are always dense in the total
space, even in examples where the generic fiber has none.
Theorem~\ref{directions} also proves the criterion of
Conjecture~\ref{relativeeq} when the projected component is
equivariantly special and preperiodic points are not dense
on the generic component upstairs.}

In the plane of Theorem~\ref{introfamily} we classify all subvarieties
with dense preperiodic points over the algebraic closure of the
function field (Theorem~\ref{absplane}). This lets us verify both
relative criteria for every family of curves in that plane, even
after a dominant change of base (Theorem~\ref{verification}).

Zhang and Yang \cite{ZY} and Goel \cite{Goel} posted their
preprints on Hexagon before we deposited this paper there.
We obtained the counterexamples in Sections~\ref{sec:absolute}
and~\ref{sec:relative} independently of Zhang and Yang.
Our tangent-line example and analysis of ramification in
Section~\ref{sec:tangent} are independent of Goel's work.

{\ESedit The rest of Part~\ref{part:ideas} traces the construction from
the power map to the moving line. Part~\ref{part:proofs} proves
the counterexamples and examines the tangent condition of
Ghioca, Tucker and Zhang on the Lattès quotient.
Part~\ref{part:questions} develops the two proposed criteria
and proves the results on polynomial extensions.}

\section{How an invariant subvariety forces splitting}\label{sec:splitting}

{\ESedit Take $\phi(z)=z^6$ and the point $-1$ in the example of
Tucker and Zhu \cite[Theorem~1.2]{TZ}. Over $\Q$ one has}
\[
 z^{6^n}+1=\prod_{j=0}^n\Phi_{2^{n+1}3^j}(z),
\]
where $\Phi_a$ is the $a$th cyclotomic polynomial. The integer
$j$ records the $3$-part of the order of a root. To see why
each new level adds a factor, write $\phi=g\circ h$ with
$g(z)=z^2$ and $h(z)=z^3$. Applying $u^3+1=(u+1)\Phi_6(u)$
successively gives
\[
 z^{6^n}+1=(z^{2^n}+1)\prod_{j=0}^{n-1}\Phi_6(z^{2^n3^j}).
\]
Each pullback by $h$ retains the point $-1$ and adds the pullback
of the residual divisor of $h(z)+1$. Commutation allows us to
apply all the pullbacks by $g$ at the end.

{\ESedit An extra coordinate easily gives an infinite forward orbit.
Under coordinatewise squaring on $\PP^2$, the point $[1:2:1]$
wanders on the invariant line $X=Z$. In the chart $Z=1$, the
first coordinate of an $n$th preimage can have order $2^j$
for every $0\le j\le n$. These orders distinguish Galois orbits.
The invariant line is precisely what prevents the orbit from
being dense.

For a positive-dimensional subvariety even a dense union of
forward images need not make the arithmetic and geometric
counts agree \cite[Question~19.10(c)]{trends}. Under the same
map the line $X=2Y$ has distinct forward images. Its $n$th
pullback $X^{2^n}=2Y^{2^n}$ is irreducible over $\Q$ by
Eisenstein and splits into $2^n$ lines over $\overline\Q$.
To force growth already over the ground field, we return to
the factorization $\phi=g\circ h$.}

\subsection*{Setwise invariance}
Suppose $g,h$ commute and $h(P)=P$. Then
$h(g^n(P))=g^n(P)$ for all $n$. A polarized endomorphism
has finite fixed locus, since on any positive-dimensional
fixed subvariety an ample line bundle would be isomorphic to
a higher tensor power of itself. Here a polarization of $h$
means an ample line bundle $M$ with $h^*M\simeq M^{\otimes e}$
for some $e>1$. The obstruction disappears if $h$ preserves
a subvariety $V$ setwise. The points of $V$ can move under
$h$, while the cycle $[V]$ still occurs in its own pullback.

\begin{prop}\label{transfer}
Let $g,h$ be commuting endomorphisms of $\PP^N$ over a number
field $K$, both of degree greater than one. Suppose that $V$ is
a proper geometrically integral subvariety over $K$ and $h(V)=V$.
For $f=g\circ h$ and $n\ge1$ one has
\[
 f^n(V)=g^n(V),\qquad N_n(f,V;K)\ge n+1.
\]
Moreover, the common preperiodic points of $g$ and $f$ are dense
in $V$.
\end{prop}
\begin{proof}
Let $c=\operatorname{codim}V$ and $e=\deg h$. Write
$h^*[V]=[V]+Z$. The cycle $Z$ is effective and has degree
$(e^c-1)\deg V>0$. Iterating and using commutation gives
\begin{equation}\label{eq:residual}
 (f^n)^*[V]=(g^n)^*[V]+\sum_{j=0}^{n-1}(g^n)^*(h^j)^*Z.
\end{equation}
Each of the $n+1$ summands is nonzero and effective. Even when
two summands share a component, their contributions to its
multiplicity add. In the forward direction $h^n(V)=V$ gives
the asserted equality.

Periodic points of the polarized restriction $h|_V$ are dense
by Fakhruddin \cite[Theorem~5.1]{Fak}. Each belongs to some
finite set $\operatorname{Fix}(h^a)$, which both $g$ and $f$
preserve.
\end{proof}

\subsection*{From a subvariety to a rational point}
At a smooth rational point $P$ of $V$ the conclusion we need is
\begin{equation}\label{eq:specialize}
 n+1\ \le\ N_n(f,V;K)\ \le\ N_n(f,P;K).
\end{equation}
When the fiber over $P$ is reduced, the second inequality has a
direct explanation. Every component over $V$ meets that fiber,
since it maps finitely and surjectively to $V$. Distinct
components cannot meet there. Indeed $f^n$ is étale above $P$,
so the inverse image of $V$ is smooth there. In particular
every component has multiplicity one and accounts for at least
one Galois orbit.

More generally, for $P\in V(K)$ let $b$ be the number of
geometric branches of $V$ at $P$. For a curve these are the
points of the normalization over $P$ after extending scalars
to $\overline K$. Lemma~\ref{specialization} gives
$N_n(f,V;K)\le b\,N_n(f,P;K)$ in every dimension. Thus the
lower bound at $P$ becomes $(n+1)/b$, with $b$ fixed as $n$
varies.

{\ESedit A point of $V$ with dense orbit would force the forward
images of $V$ to have dense union. Together with the density
of preperiodic points in Proposition~\ref{transfer}, this
would contradict Zhang's original dynamical Manin--Mumford
conjecture.}

\section{The diagonal and dynamical Manin--Mumford}\label{sec:diagonal}

{\ESedit The classical Manin--Mumford theorem rules out this combination
for multiplication by an integer greater than one on an abelian
variety. The preperiodic points in that case are precisely the
torsion points.}
Raynaud's theorem \cite{Ray} identifies the irreducible
subvarieties containing dense torsion as translates of abelian
subvarieties by torsion points. All these translates are
preperiodic. Zhang \cite[Conjecture~1.2.1]{Zhang} asked whether
an irreducible subvariety containing dense preperiodic points
must itself be preperiodic under a polarized endomorphism.

\subsection*{A common factor in the two multipliers}
On an elliptic curve $E$ with complex multiplication by $\Z[i]$,
put $\pi=2+i$ and $\pib=2-i$. Write $[a]$ for multiplication by
$a\in\Z[i]$. Consider the diagonal $D_E$ in $E^2$ and the maps
\[
 g=([\pi],[\pib]),\qquad h=([\pi],[\pi]).
\]
Both have the product polarization with multiplier five.
The torsion points on $D_E$ are preperiodic under $g$, but
the tangent lines to $g^n(D_E)$ at the origin have slopes
$(\pib/\pi)^n$. These are all distinct, since $\pi$ and $\pib$
are nonassociate primes. The curves $g^n(D_E)$ therefore have
dense union in $E^2$. This is the example of Ghioca, Tucker
and Zhang \cite[Theorem~2.2]{GTZ}.

Since $h(D_E)=D_E$, the entire sequence of forward images of
$D_E$ is unchanged when we replace $g$ by $g\circ h$. To see
what changes in the inverse images, define
\[
 \delta_n(Q_1,Q_2)=[\pi^n]Q_1-[\pib^n]Q_2.
\]
The two inverse images are
\[
 g^{-n}(D_E)=\ker\delta_n,\qquad
 (g\circ h)^{-n}(D_E)=
       \coprod_{T\in E[\pi^n]}\delta_n^{-1}(T).
\]
Indeed, the second equation is $[\pi^n]\delta_n=0$.
Bézout's identity shows that $\ker\delta_n$ is the image of
$Q\mapsto([\pib^n]Q,[\pi^n]Q)$. Thus the first inverse image
is irreducible and the second consists of $5^n$ translates of
that same elliptic curve. The ratio of the multipliers determines
the slopes of the forward images. A common factor cancels from
the ratio but reappears as a kernel in every inverse image.

For $E:y^2=x^3-2x$ over $\Q(i)$, the Galois orbits of the labels
$T$ are indexed by the annihilators $(\pi^j)$, $0\le j\le n$
(Lemma~\ref{kummer}). This is the elliptic analogue of the
{\ESedit $3$-part of the order in $z^{6^n}+1$. To keep the degree fixed
in Theorem~\ref{intropair}, we compare $g^2$ with $g\circ h$.
We first descend to $\PP^1\times\PP^1$ by taking the quotient
by sign in each coordinate, then lift to $\PP^3$ along a
rational projection.}

\subsection*{The quotient by sign}
Let $q:E\to\PP^1$ be the quotient by negation. The maps $[\pi]$
and $[\pib]$ induce Lattès maps $b_1,b_2$ on $\PP^1$. The image
$\Delta$ of $D_E$ under $q\times q$ is still wandering under
$(b_1,b_2)$ and contains dense preperiodic points. The Lattès
maps here are exceptional. For a product of nonexceptional
rational maps of the same degree, Ghioca, Nguyen and Ye
\cite[Theorem~1.1]{GNY} prove the
{\ESedit preperiodicity predicted by Zhang. For regular polynomial maps
of the affine plane, Dujardin, Favre and Ruggiero
\cite[Theorem~A]{DFR} prove that a curve with infinitely many
preperiodic points is preperiodic if one of its points at
infinity is not eventually superattracting.}

{\ESedit The distinct slopes of the images of $D_E$ suggest requiring
a dense set of preperiodic points at which the tangent space
is also preperiodic. Ghioca,}
Tucker and Zhang \cite[Conjecture~2.4 and Theorem~3.1]{GTZ}
proposed this condition and proved the resulting criterion for
group endomorphisms of abelian varieties. The quotient by sign
reveals a distinction between lifting points and lifting tangent
lines. A point above a finite orbit has finite orbit under a
finite semiconjugacy. At a ramification point infinitely many
lines can have the same image under the differential.

For example, take $Q$ of annihilator {\ESedit $(\pi^r)$ with $r\ge1$}. At time $r$
the first coordinate of $g^r(Q,Q)$ reaches the origin, where
$q$ ramifies. The second stays away from the ramification locus.
Consequently the tangent to $\Delta$ at $(q(Q),q(Q))$ becomes
vertical and has finite orbit, although the slopes upstairs
never repeat. Here a tangent line has an image whenever the
differential is nonzero on that line. Section~\ref{sec:tangent}
gives the exact criterion and examines the lifting argument in
\cite[Theorem~4.1]{GTZ}. Requiring the ambient differential to
be invertible along the whole orbit would exclude these points.

\subsection*{An auxiliary endomorphism}
There is another reason for the abundance of preperiodic points
on $D_E$. The endomorphism $h$ commutes with $g$ and fixes $D_E$
setwise. This explanation descends through $q\times q$, since
$(b_1,b_1)$ preserves $\Delta$. Ghioca and Tucker
\cite[Definition~1.1 and Conjecture~1.2]{GT} ask whether such
an explanation is always available.

More precisely, an irreducible subvariety $V$ of a smooth
projective variety $X$ is \emph{dynamically special} for a
polarized endomorphism $f$ in their sense if some $Y\supseteq V$,
some $k>0$ and some polarizable endomorphism $\Psi$ of $X$ satisfy
\[
 f^k(Y)=\Psi(Y)=Y,\qquad
 (f^k\circ\Psi)|_Y=(\Psi\circ f^k)|_Y,\qquad
 V\text{ is preperiodic under }\Psi.
\]
Their conjecture asserts that density of $f$-preperiodic points
in $V$ implies this condition. If $\bigcup_n f^n(V)$ is dense,
then $X=\bigcup_{j=0}^{k-1}f^j(Y)$ and $Y=X$. In this case it
makes no difference whether $\Psi$ is required on $X$ or only
on $Y$. For the latter definition, Gauthier and Taflin
\cite[Theorem~C]{GTaf} show that endomorphisms of $\PP^2$ of
a given degree admitting a special curve of bounded degree lie
in a proper algebraic subset of the parameter space.

This brings us back to the choice of map in
Proposition~\ref{transfer}. Given such a $\Psi$ on $\PP^N$,
one can replace $V$ by a $\Psi$-periodic image and $\Psi$ by a
power fixing that image. Its forward images under $f^k$ still
have dense union. Indeed density passes to the subsequence of
multiples of $k$ by finiteness of $f$ and then to the image
under $\Psi$ by surjectivity and commutation. The proposition
now forces splitting for the \emph{composite} of $f^k$ with
this power of $\Psi$. The two inverse images of $D_E$ computed
above explain why one cannot conclude the same for $f$ itself.

\section{Specialness and semiconjugacy}\label{sec:projection}

\subsection*{The relative scalar}
{\ESedit As Dujardin, Favre and Ruggiero \cite[p.~2]{DFR} observe,
one can embed $\PP^1\times\PP^1$ in $\PP^3$ by the Segre map
and extend the product dynamics to $\PP^3$. The Segre quadric
is then invariant. For eventual stability we need a point
on a quadric whose orbit can leave it. We therefore project
in the opposite direction,}
\[
 \rho:\PP^3\dashrightarrow\PP^1\times\PP^1,\qquad
 [U:V]\longmapsto([U],[V]),
\]
where $U,V$ are pairs of coordinates. The closure of
$\rho^{-1}(\Delta)$ is the quadric $S$ of
Theorem~\ref{intropair}. Choose homogeneous lifts $C,D$ of
$b_1,b_2$ which commute as pairs of forms
(Section~\ref{sec:prelim}). Then
\[
 B[U:V]=[C(U):D(V)],\qquad J[U:V]=[C(U):C(V)]
\]
commute, and $J(S)=S$. The maps in Theorem~\ref{intropair}
are $F=B^2$ and $G=B\circ J$. Formula~\eqref{eq:specialize}
{\ESedit gives $N_n(G,P';K)\ge n+1$ for every $P'\in S(K)$.
To prove equality at $P$, we must show that each Galois orbit
above $\rho(P)$ at level $n$ lifts to a single orbit above $P$.}

{\ESedit We can isolate the contribution of the fiber by fixing the map
$B$ and varying the point above $(2,2)$. Over $K=\Q(i)$ these
lifts are $P_\alpha=[2:1:2\alpha:\alpha]$ for $\alpha\in K^\times$. The relative
scalar $\alpha$ specifies a line $L_\alpha=\{[w:\alpha w]\}$ on $S$ through
$P_\alpha$. Proposition~\ref{line} with $m=1$ gives
\[
 N_n(B,P_\alpha;K)=N_n(B,L_\alpha;K)
   =\#\{\text{irreducible factors of }z^{5^n}-\alpha\text{ over }K\}.
\]
Every $P_\alpha$ has dense orbit, and all pullbacks of $S$ under
$B$ are geometrically irreducible. For $\alpha=3$ the binomial is
Eisenstein at $3$, even over the elliptic division fields,
which are unramified there. Each projected orbit therefore
lifts to one orbit. For $\alpha=1$ the possible orders $5^j$,
$0\le j\le n$, give $n+1$ orbits. In this case the line $L_1$
accounts for all the splitting above $P_1$ that the quadric
fails to detect. Like $S$, it is preserved by $J$.}

\subsection*{What passes to the inverse image?}
The line $L_1$ has two properties of interest. Its pullbacks
split, and its preperiodic points are dense. Both pass through
the same geometric operation. Consider a semiconjugacy of
polarized endomorphisms
\[
 \begin{tikzcd}[column sep=3.6em,row sep=1.7em]
 X\arrow[r,"f"]\arrow[d,"\sigma"']& X\arrow[d,"\sigma"]\\
 Y\arrow[r,"g"']&Y
 \end{tikzcd}.
\]
If $\sigma$ is finite and surjective, every lift of a
preperiodic point is preperiodic, since it lies over a finite
orbit. An individual lift need not have this property when
the fibers have positive dimension. We can still ask about
the distribution of such lifts in an entire fiber.

\begin{prop}\label{semiconjugacy}
Let $X,Y$ be smooth geometrically integral projective varieties
over a field $K$ of characteristic zero. Suppose $\sigma$ in
the diagram is flat and surjective with geometrically integral
fibers. For an integral subvariety $W$ of $Y$ over $K$, put
$V=\sigma^{-1}(W)$. Then $V$ is integral, and for all $n\ge1$
\[
 f^n(V)=\sigma^{-1}(g^n(W)),\qquad N_n(f,V;K)=N_n(g,W;K).
\]
Moreover, the $f$-preperiodic points are dense in $V$ if and
only if the $g$-preperiodic points are dense in $W$.
\end{prop}
\begin{proof}
After base change to any integral subvariety the generic
fiber is integral, and flatness makes it schematically dense.
Hence the whole inverse image is integral. Each fiber maps
onto the next, since $f$ is finite and the fibers are irreducible
of the same dimension. This gives the first equality. For the
second, use the same component count with multiplicities as in
Section~\ref{sec:intro}. The maps $f,g$ are finite and flat,
and flat pullback gives
\[
 (f^n)^*[V]=(f^n)^*\sigma^*[W]=\sigma^*(g^n)^*[W].
\]
Each component on the right pulls back to one component with
its original multiplicity. The argument also works over
$\overline K$.

Density descends by equivariance. Conversely, over a periodic
point a return map of the fiber is polarized, so its periodic
points are dense by \cite[Theorem~5.1]{Fak}. Pulling them back
gives dense preperiodic points over every preperiodic point.
{\ESedit If the preperiodic points are dense in $W$, the corresponding fibers
have dense union in $V$ by openness of $\sigma|_V$.}
\end{proof}

{\ESedit The density argument extends to fibers pure of the same
dimension if we take components dominating $W$ (see the proof of
Proposition~\ref{eqdensity}). It uses the dynamics on fibers
over one finite orbit at a time. Lifting a commuting
endomorphism of $Y$ that preserves $W$ would require compatible
maps between fibers over \emph{all} points of $Y$. We exploit
this distinction in the cone over $L_1$.}

\subsection*{The cone over the line}
Write $U=(x_1,y_1)$ and $V=(x_2,y_2)$. Extend $B$ to
\[
 H[U:V:z]=[C(U):D(V):z^5+x_1^5+x_2^5].
\]
Projection away from the vertex gives a rational semiconjugacy
to $B$. Its graph replaces the vertex by the space of directions
and makes the projection a $\PP^1$-bundle. The cone over $L_1$
is the plane $\Lambda=\{U=V\}$. Applying Proposition~\ref{semiconjugacy} on the graph
and then mapping back to $\PP^4$ gives dense preperiodic
points on $\Lambda$ and the same pullback counts as on $L_1$
(Proposition~\ref{cones}).

{\ESedit With $z^5$ alone in the last coordinate, $J$ would lift to
an endomorphism preserving the plane. Adding $x_1^5+x_2^5$
couples the last coordinate to both blocks. To see why no
commuting endomorphism of degree greater than one can make
$\Lambda$ preperiodic, we determine the centralizer of every
iterate of $H$ in these degrees (Proposition~\ref{central}).
Local degrees at infinity on the polynomial fibers grow with
the iterate, whereas those of the Lattès maps are at most two.
This forces a commuting map to respect the block directions.
The two added terms then constrain its action on both blocks.}

{\ESedit To lift $P_1$, we give the last coordinate a simple pole at
$7$. The elliptic and cyclotomic extensions above $P_1$ are
unramified there, so the equation for the last coordinate is
irreducible over the residue field of each projected inverse point.
Here are the two flags in coordinates over $\Q(i)$. The bottom
row gives the arithmetic counts at level $n$ for both flags.}
\[
 \begin{array}{@{}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{}}
 {[2:1:2:1:1/7]}&\in&\Lambda&\subset&\{x_1y_2=x_2y_1\}\subset\PP^4\\
 \downarrow&&\downarrow&&\downarrow\\
 {[2:1:2:1]}&\in&L_1&\subset&S\subset\PP^3\\
 \midrule
 n+1&&n+1&&1
 \end{array}
\]
{\ESedit Passage to the cone preserves the counts for the line and
the quadric over any extension of the ground field. Over
$\overline\Q$ the count for $L_1$ and $\Lambda$ is $5^n$.
Equality in the point column over $\Q(i)$ uses ramification
at $7$. Exchanging the conjugate blocks gives the descent
to $\Q$ in Corollary~\ref{rationalplane}.}

\subsection*{A line that moves inside the plane}
{\ESedit Replace $x_1^5+x_2^5$ by $t(x_1^5+x_2^5)$ for $t\in\C^\times$.
On the plane $\Lambda$ write $U=V=(x,y)$. The line $tz=y$
selects one point over each direction in $L_1$. Density in a
full fiber gives no information about this particular point.

Fix a finite direction $(x,1)$ with $x$ the image of a torsion
point of $E$. The projected orbit eventually repeats. The last
coordinate starts at $1/t$, and its pole at zero grows under
iteration. This prevents a return over $\overline{\C(t)}$.
As $t$ varies, however, the growing pole forces the equations
for return to have infinitely many solutions in $\C^\times$
(Lemma~\ref{relspecialize}). Such directions are dense in $L_1$,
so the preperiodic points are dense in the total surface.}

{\ESedit For abelian schemes, the Betti rank measures the variation
relevant to density of torsion \cite{GH}. DeMarco and Mavraki
\cite{DM} use the Green rank for families of endomorphisms.
In the example above, one contribution to the rank comes
from the direction and another from variation of the last
coordinate with $t$. The plane accounts for both. Yet the
symmetry preserving the line of directions acts downstairs,
so the plane need not be special in their sense. In
Section~\ref{sec:relative} we add blocks to make the smallest
special ambient family arbitrarily large while keeping the
Green rank of the moving line equal to two.}

\clearpage
\part{Constructions and proofs}\label{part:proofs}

\section{Complex multiplication and division points}\label{sec:prelim}

{\ESedit We begin with the arithmetic of the diagonal. The common
divisor of the two multipliers labels the components of its
inverse image by torsion points. To compare this count with
the count above a single point, we must show that the division
points with a given label form one orbit over the torsion field.}

\subsection*{The homogeneous lifts}
Take $K=\Q(i)$, $\pi=2+i$, $\pib=2-i$, and
\[
 E:y^2=x^3-2x,\qquad [i](x,y)=(-x,iy),\qquad R=(2,2).
\]
The point $R$ is nontorsion by the Nagell--Lutz theorem, since
$x(2R)=9/4$. The quotient $q$ of Section~\ref{sec:diagonal}
is the $x$-coordinate map $x:E\to\PP^1$. For $U=(X,Y)$ put
\[
 C(U)=\bigl(X(X^2+2i\pi Y^2)^2,\; Y(\pi X^2-2iY^2)^2\bigr),
 \qquad D=\overline C
\]
where the bar acts on coefficients. Products and powers of pairs
of forms denote composition. The pairs $C,D$ induce $b_1,b_2$
respectively. To check the first assertion, put
$u=x^3-2x$, $v=(x^2+2)^2/(4u)$ and
$w=-1+(3x^2-2)(x-v)/(2u)$. The doubling formula gives
$[2](x,y)=(v,wy)$. Adding $(-x,iy)$ gives
\[
 x([\pi](x,y))=u\left(\frac{w-i}{v+x}\right)^2-v+x
 =\frac{x(x^2+2i\pi)^2}{(\pi x^2-2i)^2}.
\]
The two forms have no common projective zero. At any prime
away from $2$ and $5$ this remains true after reduction. Indeed
a common zero with $XY\ne0$ would force $\pi^2+1=4(1+i)$
to vanish, and the two coordinate points remain fixed.
The assertion for $D$ follows by conjugation. Since $CD$ and $DC$
induce the same map and both take $(1,0)$ to $(1,0)$, they are equal
as homogeneous lifts.

\subsection*{The two primes above five}
For $0\ne\alpha\in\Z[i]$ write $E[\alpha]=\ker[\alpha]$ and
$E[\alpha^\infty]=\bigcup_{j\ge1}E[\alpha^j]$.

\begin{lemma}\label{kummer}
For every $j\ge1$ the Galois action over $K$ on $E[5^j]$ is the full unit group of
$\Z[i]/(5^j)$. Over $K(E[5^\infty])$ the Galois action on
$[5^j]^{-1}(R)$ is the full translation group $E[5^j]$.
\end{lemma}
\begin{proof}
The period lattice of $E(\C)$ is homothetic to a fractional
$\Z[i]$-ideal and is therefore free of rank one over $\Z[i]$.
It follows that $T_5E$ is free of rank one over
$\Z[i]\otimes\Z_5\simeq\Z_5\times\Z_5$, the factors corresponding
to $\pi$ and $\pib$. All endomorphisms are
defined over $K$. At the place $(\pi)$ of good reduction, the
endomorphism $[\pib]$ acts on the tangent space by a unit, so its
power kernels extend to finite \'etale group schemes. Inertia acts
trivially on the $\pib$-summand. The determinant is the cyclotomic
character by the Weil pairing. Since $K_{(\pi)}=\Q_5$ and the local
$5$-power cyclotomic extensions are totally ramified, inertia gives
all of $\Z_5^\times$ on the other summand. Interchanging the primes
gives the full product.

We have $R\notin[5]E(K)$. Indeed $\#E(\F_5)=10$ by direct count,
so its fivefold multiples have order dividing two. The reduction
of $R$ has nonzero $y$-coordinate.
If $R$ were divisible by $\pi$ over $K$, complex conjugation would
give divisibility by $\pib$ as well, hence by $5$ by B\'ezout.
The same argument applies to $\pib$.

Let $L=K(E[5^\infty])$. Neither divisibility is acquired over $L$.
For if $[\pi]Q=R$ with $Q\in E(L)$, the map
$z(\sigma)=\sigma Q-Q$ on $\Gal(L/K)$ takes values in $E[\pi]$.
Choose $\tau$ acting by $2$ on $E[\pi]$. The cocycle identity
and commutativity of $\Gal(L/K)$ give
\[
 (\sigma-1)z(\tau)=(\tau-1)z(\sigma)=z(\sigma).
\]
Thus $Q-z(\tau)$ would be a $K$-rational $\pi$-division point of $R$. The
conjugate argument works for $\pib$.

Choose compatible $5$-power division points of $R$. The translation
image over $L$ is a closed additive subgroup of $T_5E$, stable under
the full product of unit groups by conjugation. Modulo $5$ it projects
nontrivially onto each summand by the preceding paragraph, since a
$5$-division point multiplied by $\pib$ is a $\pi$-division point,
and conversely with the primes exchanged. Subtracting a vector from its translate
under $(2,1)$ isolates its first component, so the image modulo
$5$ contains both summands. The closed subgroup is a $\Z_5$-module,
so Nakayama's lemma gives the assertion.
\end{proof}

\subsection*{Counting orbits by the common divisor}
Fix integers $m\ge1$ and $0\le s<r\le m$. Put
\[
 a=\pi^r\pib^{m-r},\quad b=\pi^s\pib^{m-s},\quad
 h=\pi^s\pib^{m-r},\quad u=a/h,\quad v=b/h.
\]
Thus $h$ is a greatest common divisor of $a,b$, and
$u=\pi^{r-s}$, $v=\pib^{r-s}$ are coprime. Let
$\Phi=([a],[b])$ on $E^2$ and denote its quotient by $g$ on
$\PP^1\times\PP^1$.

\begin{lemma}\label{fiber}
On $\Phi^{-n}(R,R)$ two points are Galois conjugate over $K$
if and only if their images under
\[
 \delta_n(Q_1,Q_2)=[u^n]Q_1-[v^n]Q_2
\]
have the same annihilator ideal in $\Z[i]$. There are
$(sn+1)((m-r)n+1)$ orbits.
\end{lemma}
\begin{proof}
The image lies in $E[h^n]$, and varying $Q_1$ by $E[a^n]$
gives every element of $E[h^n]$. By Bézout, the map
$W\mapsto([v^n]W,[u^n]W)$ identifies $E$ with the kernel of
$\delta_n$ on $E^2$. The zero fiber in the inverse set therefore
corresponds to $[(huv)^n]^{-1}(R)$. Since $huv$ divides $5^m$,
multiplication by $5^{mn}/(huv)^n$ maps $[5^{mn}]^{-1}(R)$
onto this fiber. Lemma~\ref{kummer} gives transitivity over
$L=K(E[5^\infty])$. Every other fiber is a translate by an
$L$-rational pair of $5$-power torsion points.

It remains to count orbits on $E[h^n]$. By Lemma~\ref{kummer}
the full unit group acts on this cyclic $\Z[i]$-module. Its
orbits are indexed by the annihilator ideals
$(\pi^j\pib^k)$ with $0\le j\le sn$ and $0\le k\le(m-r)n$.
\end{proof}

\section{Tangent lines on the Lattès quotient}\label{sec:tangent}

{\ESedit The quotient by sign enters twice in our argument. In
Section~\ref{sec:projective} we count the components it
identifies. Here we examine its effect on the tangent lines
of Section~\ref{sec:diagonal}. For an endomorphism $B$ of a
smooth complex variety $X$, consider the rational map}
\[
 \widehat B:\operatorname{Gr}_1(TX)\dashrightarrow
             \operatorname{Gr}_1(TX),\qquad
 (p,\ell)\longmapsto(B(p),dB_p(\ell)).
\]
We follow a line whenever $dB_p$ is nonzero on it. A pair is
preperiodic if every step is defined in this sense and the
orbit is finite. This convention matters at a critical point of $B$.

Goel \cite[Theorem~A]{Goel} gave a counterexample to the
tangent-space conjecture of Ghioca, Tucker and Zhang in which
even the fifth-order jets of a wandering diagonal have finite
orbits at a dense set of points. His example uses the quotient
of an elliptic curve by $\mu_6$. For the quotient by sign,
Proposition~\ref{tangent} determines exactly which points of
the diagonal have preperiodic tangent lines.

\begin{lemma}\label{tangentlift}
Let $\rho:M\to X$ be a finite surjection of smooth irreducible
complex varieties, with endomorphisms $F,B$ satisfying
$\rho F=B\rho$. Let $L\subset T_uM$ be a line such that
$\ell=d\rho_u(L)$ is a line and $(\rho(u),\ell)$ is preperiodic
under $\widehat B$. If $\rho$ is unramified at one point on
the eventual cycle of $u$, then $(u,L)$ is preperiodic under
$\widehat F$.
\end{lemma}
\begin{proof}
The points $u_n=F^n(u)$ lie over a finite set, so $u$ is
preperiodic. Put $p=\rho(u)$ and $p_n=B^n(p)$. The diagram
\[
 \begin{tikzcd}[column sep=4em,row sep=2em]
 T_uM \arrow[r,"d(F^n)_u"] \arrow[d,"d\rho_u"'] &
 T_{u_n}M \arrow[d,"d\rho_{u_n}"]\\
 T_pX \arrow[r,"d(B^n)_p"'] & T_{p_n}X
 \end{tikzcd}
\]
shows that $L_n=d(F^n)_u L$ is a line at every step, since its
image is a line. At every visit to an unramified point we have
\[
 L_n=(d\rho_{u_n})^{-1}\bigl(d(B^n)_p\ell\bigr).
\]
There are infinitely many such visits and only finitely many
possible pairs on the right. Some $(u_n,L_n)$ therefore repeats.
\end{proof}

Take $F=([\pi],[\pib])$ on $E^2$, $B=(b_1,b_2)$ on
$X=(\PP^1)^2$ and $\rho=q\times q$. Recall that $q=x$ is
ramified precisely at $E[2]$. The map $B$ is polarized by
$\mathcal O(1,1)$ with multiplier five.

\begin{prop}\label{tangent}
The diagonal $\Delta\subset X$ is wandering under $B$.
For $Q\in E$ and $p=(q(Q),q(Q))$, the pair $(p,T_p\Delta)$
is preperiodic under $\widehat B$ if and only if
\begin{equation}\label{eq:annihilator}
 2Q\in\bigl(E[\pi^\infty]\cup E[\pib^\infty]\bigr)
          \setminus\{O\},
\end{equation}
where $O$ is the origin of $E$. In particular the points of
$\Delta$ with preperiodic tangent line are Zariski dense.
\end{prop}
\begin{proof}
The elliptic curves $F^n(D_E)$ have pairwise distinct slopes at
the origin. Each is an irreducible component of
$\rho^{-1}(B^n(\Delta))$ by finiteness and dimension. Finitely
many images of $\Delta$ could account for only finitely many
such components.

First suppose $2Q\ne O$. Differentiating the quotient identities
at $Q$, with $x_0=q(Q)$, gives
\[
 \begin{aligned}
 d(b_1^n)_{x_0}\,dq_Q&=dq_{[\pi^n]Q}\,d[\pi^n]_Q,\\
 d(b_2^n)_{x_0}\,dq_Q&=dq_{[\pib^n]Q}\,d[\pib^n]_Q.
 \end{aligned}
\]
The map $dq_Q$ is invertible and the isogenies are étale.
The first derivative on the left vanishes exactly when
$[\pi^n](2Q)=O$, and the second exactly when $[\pib^n](2Q)=O$.
By coprimality, at most one of these events can ever occur.
If one occurs, $Q$ is torsion and $p$ has finite orbit. For
$0\ne v\in T_{x_0}\PP^1$ the tangent vector
\[
 d(B^n)_p(v,v)=\bigl(d(b_1^n)_{x_0}v,d(b_2^n)_{x_0}v\bigr)
\]
never vanishes and eventually stays vertical or horizontal.
This gives a finite orbit of lines. If neither event occurs,
$\rho$ is unramified along the full orbit of $(Q,Q)$.
Lemma~\ref{tangentlift} would lift a preperiodic tangent line to
one on $D_E$, whose successive slopes $(\pib/\pi)^n$ are distinct.

If $2Q=O$, both multipliers permute $E[2]$. Choose a common
return time $k>0$ at $Q$. In a uniformizing coordinate $z$
centered at $Q$, negation acts by $z\mapsto-z$, so $z^2$ is
a local coordinate downstairs. The return multipliers are
$\pi^{2k}$ and $\pib^{2k}$. The return slopes
$(\pib/\pi)^{2kj}$, $j\ge0$, are again distinct.

Finally, for each $r\ge1$ take $Q_r$ of annihilator $(\pi^r)$.
These points satisfy \eqref{eq:annihilator} and have distinct
images under $q$, since negation preserves the annihilator.
\end{proof}

\subsection*{Ramification at a return}
With the rational action specified above, Proposition~\ref{tangent}
gives a counterexample to the sufficiency of the tangent condition
in \cite[Conjecture~2.4]{GTZ} (Conjecture~1.4 in the preprint).
As Goel \cite[\S2.1]{Goel} observed, the lifting argument in
\cite[Theorem~4.1, Step~4, pp.~5114--5115]{GTZ} requires control
of ramification along the forward orbit. Both components of
$\rho^{-1}(\Delta)$, the diagonal and the anti-diagonal, meet
the ramification locus of $\rho$ only over $E[2]$. This ensures
that $d\rho$ identifies the initial lines at almost every point
of either component. At a return, however, distinct lines
upstairs can have the same image.

Indeed take $u=(Q_r,Q_r)$ and choose $k>0$ with
$\pib^k\equiv1\bmod\pi^r$. Then $u_{r+k}=u_r=(O,[\pib^r]Q_r)$.
At this same point the lines
\[
 L_r=\C(\pi^r,\pib^r),\qquad
 L_{r+k}=\C(\pi^{r+k},\pib^{r+k})
\]
are distinct in translation coordinates. Yet
$d\rho_{u_r}(v_1,v_2)=(0,dq_{[\pib^r]Q_r}v_2)$ sends both to
the vertical line. All the subsequent returns give distinct
lines with that same image. Starting on the anti-diagonal
just changes the sign of the slopes. Thus neither component
has even one preperiodic tangent pair upstairs.

Goel \cite[\S2.1]{Goel} also identifies this lifting step in
the Lattès cases treated by Ghioca, Nguyen and Ye
\cite{GNYsplit,GNY}. The example
concerns the action on individual tangent lines. If instead
$dB$ is required to be invertible at every step of the ambient
orbit, an initially unramified lift stays unramified by the
chain rule. Lemma~\ref{tangentlift} then applies.

\section{Eventual stability in projective space}\label{sec:projective}

{\ESedit We return to the inverse images counted in Lemma~\ref{fiber}.
After taking the quotient by sign, we must still account for
the relative scalar in the projection from $\PP^3$. Fix $m\ge1$
and $0\le s<r\le m$ as in Section~\ref{sec:prelim}. For two
blocks $U,V$ of two homogeneous coordinates each, put}
\[
 F_{r,s}([U:V])=
 [C^r D^{m-r}(U): C^s D^{m-s}(V)],\qquad c=s+m-r.
\]
The two blocks induce on $\PP^1\times\PP^1$ the quotient $g$
of $\Phi=([a],[b])$. Recall the point and the quadric
\[
 P=[2:1:6:3],\qquad S=\{[U:V]\in\PP^3:\det(U,V)=0\}.
\]

\begin{theorem}\label{main}
The maps $F_{r,s}$ are commuting endomorphisms of degree $5^m$.
The forward orbit of $P$ is Zariski dense for each of them, and all its
inverse images are reduced. For every $n\ge1$,
\begin{align*}
 N_n(F_{r,s},P;K)&=N_n(F_{r,s},S;K)=(sn+1)((m-r)n+1),\\
 N_n^{\rm geom}(F_{r,s},S)&=(5^{cn}+1)/2.
\end{align*}
All these maps have the same canonical height. The quadric $S$ contains
a Zariski-dense set of their common preperiodic points and is wandering
for each map.
\end{theorem}

{\ESedit For $m=2$ we recover Theorem~\ref{intropair} with
$F=F_{2,0}$ and $G=F_{2,1}$. The choice of $3$ in the second
block of $P$ controls ramification in its inverse fibers.
Density of the forward orbit will hold for every nonzero
relative scalar. This last assertion depends on the dynamics
in the two blocks, as the following example illustrates.}

\subsection*{Lifting a dense orbit from the product}
{\ESedit Consider coordinatewise squaring on $\PP^3$ and two points
projecting to $([2:1],[3:1])$ under $\rho$.} The orbit of $[2:1:3:1]$ stays in the hyperplane
where the second and fourth coordinates agree. The orbit of
$[2:1:15:5]$ is dense in $\PP^3$. Indeed, distinct monomials
take distinct positive values at $(2,15,5)$, so the term with
largest monomial value eventually dominates in any nonzero
polynomial.

\begin{prop}\label{blocks}
Over an algebraically closed field $\Omega$ of characteristic
zero, let $b_0,\ldots,b_l$ be endomorphisms of $\PP^1$ of the
same degree $d>1$. Choose degree-$d$ homogeneous lifts $B_i$
and put
\[
 B[U_0:\cdots:U_l]=[B_0(U_0):\cdots:B_l(U_l)].
\]
Fix a tuple of directions with dense orbit under $\prod_i b_i$
on $(\PP^1)^{l+1}$. Let $r$ be the number of indices $i$ for which
some point $p$ has finite backward orbit $\bigcup_{n\ge0}b_i^{-n}(p)$.
As $P=[U_0:\cdots:U_l]$ varies over the lifts of the tuple,
the codimension of its orbit closure in $\PP^{2l+1}$ takes
every integer value from $0$ to $\max(0,r-1)$ and no others.
In particular every lift has dense orbit if and only if $r\le1$.

Suppose now that $b_i$ is induced by $[a_i]$ on $E$, where the
$a_i\in\Z[i]\subset\Omega$ have norm $d$ and no quotient $a_i/a_j$
for $i\ne j$ is a root of unity. Then every point with
$[U_i]=x(R_i)$ for nontorsion $R_i\in E(\Omega)$ in each block
has dense orbit.
\end{prop}

\begin{proof}
\textit{The upper bound.}
Order the $r$ maps first, starting at index zero. For any lift
choose a periodic component $Z$ of its orbit closure dominating
the directions. Indeed the closures of successive tails stabilize
and $B$ permutes the resulting components. At the generic point write
\[
 U_0=(t_0,1),\qquad U_i=y_i(t_i,1)\quad (1\le i\le l).
\]
Extend the independent $t_i$ to a transcendence basis of
$\Omega(Z)$ by some of the $y_i$. We show that omitting $y_j$
forces $b_j$ to have a point with finite backward orbit.

Let $K$ be generated over $\Omega$ by the basis except $t_j$.
Then $\Omega(Z)$ is finite over $K(t_j)$. Pullback $\sigma$
by a return $B^k$ sends $K$ into itself and satisfies
$\sigma U_j=c B_j^k(U_j)$ with $c\in K^\times$, since
normalization uses only $t_0$. Extend $\sigma$ to an algebraic
closure of $\Omega(Z)$. It sends $\overline K$ into itself, hence acts on
the function field $\overline K\,\Omega(Z)$ of a curve.

For a place $v$ of this curve let $v(U_j)$ be the smaller
valuation of its entries. Their ratio is nonconstant, so
$U_j$ has a pole. As $B_j^k$ has no common projective zero,
$v(\sigma U_j)=d^k v(U_j)$. Thus $v\mapsto v\circ\sigma$,
after normalization, maps the finite set of poles into itself.
Pass to a further return fixing one such pole $v$ up to scaling.
Evaluating on $U_j$ gives $v\circ\sigma=d^k v$.

Choose a linear fractional coordinate $u$ over $\overline K$
vanishing at $p=t_j(v)$. Since $\sigma(t_j)=b_j^k(t_j)$,
\[
 v\bigl(u^\sigma(b_j^k(t_j))\bigr)=d^k v(u(t_j)).
\]
The simple zero of $u^\sigma$ is $\sigma(p)$, so
$b_j^k(p)=\sigma(p)$ with local degree $d^k$. Being critical
for $b_j^k$, the point $p$ lies in $\Omega$, whence $\sigma(p)=p$.
Thus $p$ is totally invariant under $b_j^k$. Only scalars with
$1\le j<r$ can be omitted, proving the bound.

\smallskip\noindent\textit{Elliptic directions.}
Here $r=0$. Indeed, writing $\nu(p)$ for the ramification
index of $x$ above $p$, étaleness of the isogenies gives
\begin{equation}\label{boundedlocal}
                  e_p(b_i^n)=\nu(b_i^n(p))/\nu(p)\le 2.
\end{equation}
A finite backward orbit would give total ramification for
arbitrarily high iterates. A periodic component of the orbit
closure of $(R_i)_i$
containing infinitely many orbit points dominates each copy of
$E$ since each $R_i$ is nontorsion. A return is polarized by
the product polarization. By generic smoothness and
\cite[Theorem~5.1]{Fak} there is a smooth periodic point where
all projection differentials are nonzero. The tangent space
there is invariant under $\operatorname{diag}(a_0^n,\ldots,a_l^n)$
for some $n>0$. The eigenvalues are distinct, so it is spanned
by coordinate axes and must contain them all. Density descends
from $E^{l+1}$ under $x^{\times(l+1)}$.

\smallskip\noindent\textit{Attainment.}
{\ESedit For $r\le1$ the upper bound suffices. For $r\ge2$ choose
a point with finite backward orbit in each of the first $r$
blocks. A common iterate $k$ makes these points}
totally invariant, since each map permutes its finite backward
orbit. Scale linear forms $\ell_i$ vanishing there so that
$\ell_i\circ B_i^k=\ell_i^D$ with $D=d^k$. They are nonzero
on the given directions. Using them as second coordinates makes
$B^k$ act on $y_1,\ldots,y_{r-1}$ by $D$th powers.

Fix $0\le h<r$. The directions at times $kn$ remain dense by
finiteness and irreducibility. Adjoin to them the $D^n$th powers
of $l+1+h$ distinct rational primes. Every infinite subsequence of
the powers is dense in the torus by the monomial argument
above, since density of rational points can be tested over $\C$.
A component of the joint orbit closure dominating the directions
contains infinitely many orbit points, so it dominates the torus. Its dimension is at least $l+1+h$, so
$h$ added coordinates are algebraically independent over the directions.

Use these primes as initial values of $y_1,\ldots,y_h$ and set
$y_i=1$ for $h<i<r$, lifting the other directions arbitrarily.
By construction the joint orbit of the directions and the first
$h$ scalars is dense. On a periodic component of the $B^k$-orbit
closure dominating these coordinates, include them in the basis.
By the first part only the $r-1-h$ constant scalars are omitted.
Their independent linear equations hold on the entire $B^k$-orbit,
so its closure has codimension $r-1-h$. The full orbit has the
same dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The homogeneous identities of Section~\ref{sec:prelim} give
commutation and the degree. On the complement of the two lines
$U=0$ and $V=0$ the map
$\rho([U:V])=([U],[V])$ is a $\G_m$-bundle and
$\rho F_{r,s}=g\rho$. This open set is totally invariant.

\smallskip\noindent\textit{The point count.}
The map $x\times x$ is a Galois-equivariant bijection from
$\Phi^{-n}(R,R)$ to $g^{-n}(2,2)$, since exactly one of the two signs
in each coordinate maps to $R$. All these inverse images are reduced
since the isogenies are \'etale and the points upstairs are nontorsion.
Above any projected inverse point, take representatives $U_0,V_0$
over its residue field, normalized to have maximum norm one at a
chosen place over $3$. This field is unramified at $3$ because the
division points above $R$ are obtained by isogenies of $5$-power
degree on a curve of good reduction at $3$. Indeed the isogenies
extend to finite \'etale maps there, and one can pull back the section
$R$ over the local ring.

Let $A_n,B_n$ denote the two iterated blocks. We have
$A_n(U_0)=\lambda(2,1)$ and $B_n(V_0)=\mu(2,1)$ with $\lambda,\mu$
units by good reduction. The points over this inverse point have the
form $[U_0:zV_0]$ with
\[
 z^{5^{mn}}=3\lambda/\mu.
\]
The binomial is Eisenstein at the chosen place. Thus there is one
orbit above each projected orbit. All roots are simple, so the
lifted fiber is reduced.
Lemma~\ref{fiber} proves the point count.

\smallskip\noindent\textit{The quadric.}
On the bundle, $S$ lies over the diagonal. The inverse image of the
diagonal under $g^n$, lifted to $E^2$, has equations
$[a^n]Q_1=\pm[b^n]Q_2$. For the plus sign the curves are
\[
 C_T=\{(Q_1,Q_2):[u^n]Q_1-[v^n]Q_2=T\},
 \qquad T\in E[h^n].
\]
These are irreducible translates of the kernel of $\delta_n$ in Lemma~\ref{fiber}.
Changing one sign exchanges the two families, which have distinct
tangent lines. Simultaneous negation identifies $C_T$ with $C_{-T}$.
These are all identifications since $x\times x$ is the quotient
by independent signs. The components downstairs are therefore
indexed by $E[h^n]/\{\pm1\}$. All multiplicities are one, as the
maps are \'etale at the generic points concerned. Pullback along
the bundle preserves irreducibility and multiplicity, and the
omitted lines cannot be divisor components. Since $\#E[h^n]=5^{cn}$
is odd, the asserted geometric count follows. Negation preserves
annihilators, giving the arithmetic count as well.

\smallskip\noindent\textit{Density.}
The two block multipliers have quotient
$a/b=(\pi/\pib)^{r-s}$, which is not a root of unity.
Both directions of $P$ lift to the nontorsion point $R$.
Proposition~\ref{blocks} therefore gives density for $P$
and for every {\ESedit $[w:\alpha w]$ with $w=(2,1)$ and $\alpha\ne0$}.

\smallskip\noindent\textit{Heights and preperiodic points.}
For an endomorphism $f$ of projective space of degree $d>1$,
write $h$ for the absolute logarithmic height. The canonical
height of Call and Silverman \cite{CS} satisfies
\[
 \widehat h_f(P)=\lim_{n\to\infty}d^{-n}h(f^n(P)),\qquad
 \widehat h_f\circ f=d\widehat h_f,\qquad \widehat h_f=h+O(1).
\]
Over a number field its zero set consists of the preperiodic
points by Northcott's theorem. If $g$ is an endomorphism of
degree $e>1$ commuting with $f$, then $e^{-1}\widehat h_f\circ g$
satisfies the same functional equation as $\widehat h_f$ and
differs from $h$ by a bounded function. Uniqueness gives
$\widehat h_f\circ g=e\widehat h_f$, whence
$\widehat h_g=\widehat h_f$. Applying this to $J=[C:C]$
and to each $F_{r,s}$ proves the height assertion.
On $S\simeq\PP^1\times\PP^1$, parametrized by
$([w],[\lambda:\mu])\mapsto[\lambda w:\mu w]$, the restriction of $J$
is the product of the map induced by $C$ and the fifth-power map.
Images of torsion points paired with roots of unity give a dense set
of common preperiodic points for all the maps. Since $S$
contains $P$, the union of its forward images is dense, and $S$
is wandering.
\end{proof}

\subsection*{Descent to the rationals}
Under a finite extension $K'/K$ in characteristic zero each
component splits into at most $[K':K]$ components with unchanged
multiplicities. Thus
\[
 N_n(f,V;K)\le N_n(f,V;K')\le [K':K]N_n(f,V;K),
\]
where over $K'$ we pull back the entire base-changed cycle.
For the following pair we can compute exactly which orbits
merge under descent.

\begin{cor}\label{rational}
There are two commuting endomorphisms of $\PP^3$ over $\Q$ of the
same degree $125$, with the same canonical height and a common
rational point of dense orbit for both, whose arithmetic counts at
level $n$ are respectively $1$ and $(n+1)(n+2)/2$.
\end{cor}
\begin{proof}
Take $m=3$ and the two maps $F_{3,0}$ and $F_{2,1}$.
Conjugation on $K/\Q$ interchanges their blocks.
The linear change of variables
\[
 T([X:Y])=[X+iY:X-iY],\qquad X,Y\in\mathbb A^2,
\]
therefore makes $T^{-1}F_{r,s}T$ rational over $\Q$ in both cases.
For $w=(2,1)$ take the rational point $[3w:-2w]$ in these coordinates.
It maps by $T$ to $[\gamma w:\bar\gamma w]$ with $\gamma=3-2i$.

Use the proof of Theorem~\ref{main} at the prime $(\bar\gamma)$ over
$13$, replacing $3$ in the relative scalar by $\bar\gamma/\gamma$,
which has valuation one. The blocks have good reduction there
since $\pi^2+1=4+4i$ is a unit. Thus the Eisenstein argument
applies, and density holds for every nonzero relative scalar.
Over $K$ the counts are $1$ and $(n+1)^2$. In the second case,
the labels of the orbits are the ideals $(\pi^j\pib^k)$,
$0\le j,k\le n$. In the original blocks the descent involution
conjugates and interchanges the coordinates, so $\delta_n$ is sent
to $-\overline{\delta_n}$ since $u=\pi$, $v=\pib$ and $R$ is
rational. Hence $(j,k)$ is sent to $(k,j)$. The number of unordered
pairs with repetition is $(n+1)(n+2)/2$.
\end{proof}

\subsection*{A wandering line inside the quadric}\label{sec:line}
{\ESedit For $F=F_{m,0}=[C^m:D^m]$ the quadric has a single geometric
component above it at every level. Now fix this map and vary
the relative scalar $\alpha$ in
\[
 L_\alpha=\{[w:\alpha w]:[w]\in\PP^1\},\qquad
 P_\alpha=[2:1:2\alpha:\alpha]\qquad(\alpha\in K^\times,\ K=\Q(i)).
\]
In particular $P_3$ is the point in Theorem~\ref{main}.
Pulling back the line through $P_\alpha$ determines exactly how
many Galois orbits occur above $P_\alpha$.}

\begin{prop}\label{line}
{\ESedit Every $P_\alpha$ has dense forward orbit. For $\alpha=1$,}
\[
 N_n(F,P_1;K)=N_n(F,L_1;K)=mn+1,\qquad
 N_n^{\rm geom}(F,L_1)=5^{mn}.
\]
At $P_3$ we have $N_n(F,P_3;K)=1$. More generally
{\ESedit $N_n(F,P_\alpha;K)=N_n(F,L_\alpha;K)$ is the number of irreducible factors
of $z^{5^{mn}}-\alpha$ over $K$. These counts are unbounded exactly when
$\alpha$ is a root of unity.}
\end{prop}

\begin{proof}
{\ESedit For each $\zeta^{5^{mn}}=\alpha$ there is a curve in $F^{-n}(L_\alpha)$}
parametrized by
\[
 [w]\longmapsto [D^{mn}(w):\zeta C^{mn}(w)].
\]
This follows from commutation of the homogeneous lifts. The projection of
this parametrization to the product
is generically injective. Indeed, it comes
from $Q\mapsto ([\pib^{mn}]Q,[\pi^{mn}]Q)$ on $E$ followed by
$x\times x$. Equal signs determine $Q$ up to sign by coprimality,
and unequal signs force $[5^{mn}]Q$ to have order dividing two.
Thus the curves are distinct. They exhaust the pullback since the
projected inverse diagonal is irreducible by the proof of
Theorem~\ref{main} and there are
exactly $5^{mn}$ choices of relative scalar over its generic point.
{\ESedit The omitted coordinate lines map to themselves and miss $L_\alpha$.}
All multiplicities are one by generic \'etaleness. Galois acts on the
labels in the usual way, proving the factor formula.

{\ESedit For the fiber over $P_\alpha$, the same parametrization gives a}
Galois-equivariant bijection with
\[
{\ESedit  [5^{mn}]^{-1}R \ \times\ \{\zeta:\zeta^{5^{mn}}=\alpha\}.}
\]
Here $w$ represents $x(Q)$ for a point $Q$ in the first set.
The signs of the two elliptic coordinates are determined by
the requirement that both map to $R$. Coprimality then determines
{\ESedit $Q$, and the relative scalar determines $\zeta$. Both the fiber
and the displayed product have $5^{3mn}$ points. Indeed, the
projected fiber is reduced of size $5^{2mn}$ and the power map
is étale away from zero and infinity.}
Over $L=K(E[5^\infty])$ the joint image acts by translations in
$E[5^{mn}]\times\mu_{5^{mn}}$. Its projection onto the first factor
is surjective by Lemma~\ref{kummer}. To see why fixing a radical
does not shrink this projection, choose a Galois element acting
by $-1$ on $T_5E$. Its determinant is one, so conjugation takes
a translation $(T,\xi)$ to $(-T,\xi)$. Dividing gives $(2T,1)$,
and $2$ is a unit modulo $5$. Thus the first set is transitive
even with a chosen radical fixed, giving the asserted equality.

{\ESedit If $\alpha$ is torsion its order divides four, so scaling reduces to
$\alpha=1$. The full cyclotomic image gives one orbit for each order}
$5^j$, $0\le j\le mn$. Otherwise some finite place $v$ of $K$
{\ESedit satisfies $v(\alpha)\ne0$, since the units of $\Z[i]$ are roots of}
unity. Normalize $v(K^\times)=\Z$. Every root has valuation
{\ESedit $v(\alpha)/5^{mn}$, so its degree is at least the denominator
$5^{mn}/\gcd(5^{mn},|v(\alpha)|)$. Thus there are at most $|v(\alpha)|$}
factors.

Finally $L_1$ is invariant under $[C:C]$, so it contains dense
{\ESedit common preperiodic points. Proposition~\ref{blocks} gives density of the orbit of $P_\alpha$
for every nonzero $\alpha$.}
\end{proof}

\subsection*{Specialization with multiplicities}
{\ESedit In Corollary~\ref{relcounts} a moving line lies between a
point and a plane whose counts agree. To determine the count
for the line, we use the fact that along a flag of smooth
subvarieties the count can only increase as the subvariety
gets smaller.

We prove the specialization inequality of
Section~\ref{sec:splitting} in a form that allows singular
subvarieties and nonreduced inverse images. For a finite
surjective self-map of a smooth geometrically integral projective
variety, flatness follows from miracle flatness. In the count
$N_n$ each multiplicity is the length of the local ring of the
inverse image at the generic point of the component. The
geometric branches of $V$ at the generic point $\eta_W$ of $W$
correspond to the minimal primes of the strict henselization
of $\mathcal O_{V,\eta_W}$.}

\Needspace{8\baselineskip}
\begin{lemma}[Specialization]\label{specialization}
Let $f:X\to X$ be a finite surjective morphism of a smooth
geometrically integral projective variety over a field $K$ of
characteristic zero. Let $W\subset V$ be integral subvarieties
defined over $K$.
Let $b$ be the number of geometric branches of $V$ at the generic
point of $W$. Then
\[
 N_n(f,V;K)\le b\,N_n(f,W;K).
\]
In particular $b=1$ if $V$ is smooth along a dense open of $W$.
\end{lemma}
\begin{proof}
Restrict $f^n$ by base change
to $V$ and let $A$ be the local ring of $V$ at the generic point of
$W$. The resulting finite flat algebra over $A$ has generic fiber
a product of local Artin rings of lengths $m_i$, one for each
component above $V$. Its closed fiber has local rings of lengths
$l_j$ at its closed points $y_j$, so $\sum_j l_j=N_n(f,W;K)$.

Pass to the strict henselization $A'$ of $A$. It is reduced with
$b$ minimal primes. For each $y_j$ choose one geometric lift and
let $B_j$ be the corresponding local factor of the finite algebra
over $A'$. Each $B_j$ is finite free over $A'$ by flatness. Its rank is
$l_j$, as may be seen on the closed fiber since the residue
field extensions are separable.
Every generic component $i$ specializes to some $y_j$ by finiteness
and surjectivity of that component onto $V$. Assign it to one such
$j$. The map from the local ring at $y_j$ to $B_j$ is flat by base change and
localization. It is local, hence faithfully flat.
Going down therefore gives a prime of $B_j$ over component $i$,
lying over some minimal prime of $A'$ since the generic fiber
of $A'$ over $A$ is zero-dimensional.

Over the fraction field of each branch, a generic factor that occurs
in $B_j$ contributes at least $m_i$ to the dimension. Indeed a
composition series of the original Artin factor has $m_i$ copies
of its residue field, and after extension and projection to a
surviving local factor each copy contributes at least one dimension.
Summing the ranks over the $b$ branches gives
the bound $b l_j$ for the sum of the $m_i$ assigned to $j$.
Summing over $j$ proves
the claim.
\end{proof}

\section{Polynomial extensions and commuting endomorphisms}\label{sec:commuting}

{\ESedit We now pass from the line and quadric in $\PP^3$ to their
cones in $\PP^4$. The count for a full cone is independent of
the coefficients of the monic polynomial in the last coordinate.
For a single point on the cone we will control the extra equation
by a valuation. The choice of coefficients becomes decisive
when we ask which endomorphisms commute with an iterate.}

Let $K$ be a field of characteristic zero and let $B$ be a
homogeneous lift of a degree-$d$ endomorphism $f$ of $\PP^N$,
$d>1$. For a homogeneous form $p(W,z)$ of degree $d$, monic
in $z$, put
\[
 H[W:z]=[B(W):p(W,z)],\qquad
 H^n(W,z)=(B^nW,P_{n,W}(z))
\]
in projective and homogeneous coordinates respectively.
Projection from the vertex $[0:\cdots:0:1]$ intertwines $H$ and $f$.

\begin{prop}\label{cones}
For an irreducible $Y\subseteq\PP^N$ defined over $K$ let
$\widetilde Y$ be the cone over $Y$ with this vertex. Then
\[
 H^n(\widetilde Y)=\widetilde{f^n(Y)},\qquad
 N_n(H,\widetilde Y;K)=N_n(f,Y;K).
\]
If $Y$ contains dense preperiodic points, so does $\widetilde Y$.
Over a number field the same holds for points of arbitrarily
small canonical height.
\end{prop}
\begin{proof}
Resolve the projection by its graph
\[
 \Gamma=\{([W:z],[v]):W\in\langle v\rangle\}
       \subseteq\PP^{N+1}\times\PP^N.
\]
The map $H\times f$ preserves $\Gamma$ and polarizes it by
$\mathcal O(1,1)|_\Gamma$. In the diagram
\begin{equation}\label{eq:graph}
 (\PP^{N+1},H)\ \xleftarrow{\ p_1\ }\
 (\Gamma,(H\times f)|_\Gamma)\ \xrightarrow{\ p_2\ }\
 (\PP^N,f)
\end{equation}
both projections are equivariant, and $p_2$ is a projective
line bundle with fibers $[\lambda v:z]$. Apply
Proposition~\ref{semiconjugacy} to $p_2$. Taking the image
under $p_1$ gives the forward images and the density assertion
for $\widetilde Y=p_1(p_2^{-1}(Y))$. For the counts, $p_1$ is
an isomorphism off the vertex. Every component over $Y$ in
the graph meets this open set since it is a full inverse
image under $p_2$. No component of $(H^n)^{-1}(\widetilde Y)$
is supported at the vertex by flatness. Thus the counts also
agree on $\PP^{N+1}$.

Over a number field suppose that for each $\epsilon>0$ the points
of $Y$ of canonical height less than $\epsilon$ are dense.
For $[W]\in Y$ and any $n$, choose a nonzero entry $u$ of
$B^nW$ and solve $P_{n,W}(z)=\zeta u$ as $\zeta$ ranges over
roots of unity. The ordinary projective heights of $[B^nW:\zeta u]$
and $[B^nW]$ agree. The resulting infinitely many lifts satisfy
\[
 \widehat h_H([W:z])=\widehat h_f([W])+O(d^{-n})
\]
uniformly in $W,n,\zeta$, by the functional equations. This gives
the assertion by varying $[W]$ and $n$.
\end{proof}

\subsection*{Lifting a point with dense orbit}
A prescribed lift of a point with dense orbit can lie on a
proper invariant subvariety. We choose a pole of its last
coordinate at a place where the fields of definition of the
inverse points downstairs have bounded ramification. This
forces large degrees in the inverse fibers and rules out a
periodic hypersurface through a tail of the lifted orbit.
Over a number field, when $f$ is
postcritically finite and the base point is off its postcritical
locus, the ramification bound below holds with $e=1$ away from
finitely many places by Bridy et al.~\cite[Theorem~3]{BIJ}.

\begin{prop}\label{liftcounts}
Let $Q=[w:z_0]\in\PP^{N+1}(K)$ with $P=[w]\in\PP^N(K)$.
At a discrete valuation $v$ with $v(K^\times)=\Z$, suppose $B,p$ are
integral, the reduction of $B$ has no common projective zero,
$w$ is integral with a unit coordinate, and
$v(z_0)=-b<0$. Suppose the ramification indices above $v$ in
the residue fields of all inverse points of $P$ are bounded by $e$.
Then
\[
 N_n(f,P;K)\le N_n(H,Q;K)\le be\,N_n(f,P;K).
\]
If $be=1$ and the base fibers are reduced, the lifted fibers
are reduced. Moreover $Q$ has dense orbit if and only if $P$ does.
\end{prop}
\begin{proof}
\textit{Inverse fibers.} Represent each closed inverse point of $P$ by a vector $W$ over
its residue field primitive at a place above $v$. Then
$B^nW=\lambda w$ with $\lambda$ a unit. The last equation is
\[
 P_{n,W}(z)=\lambda z_0.
\]
Every root has valuation $-b/d^n$, since the polynomial on the
left is monic and integral. Hence its degree over the residue
field is at least $d^n/(be)$ by the value group index. There
are at most $be$ factors counted with multiplicity, and if
$be=1$ the equation is irreducible and separable. The length
of the base point in the inverse fiber multiplies each of these
multiplicities. Indeed the last equation is monic over the local
Artin ring of that point, so a composition series of the base
ring pulls back to a filtration with successive quotients the
closed fiber algebra. This proves the inequalities.

\smallskip\noindent\textit{A hypothetical periodic hypersurface.}
Suppose $P$ has dense orbit but $Q$ does not. The closures of
successive tails of the orbit of $Q$ stabilize, and $H$ permutes
the irreducible components of the stabilized closure. One must
dominate $\PP^N$ under projection, so is a periodic hypersurface
containing infinitely many orbit points. Write its irreducible
homogeneous equation as $R(W,z)=0$, of positive degree in $z$,
with leading coefficient $a(W)$. Let $k$ be a period of the hypersurface.

For each prime divisor $D$ of $\PP^N_{\overline K}$ take the
valuation along its affine cone and extend it to an algebraic
closure of $\overline K(W)$. Put
\[
 c_D=\max_{R(W,\xi)=0}\{0,-\operatorname{ord}_D(\xi)\},
 \qquad Z=\sum_D c_D D.
\]
Changing the extension permutes the valuations of the roots,
so $c_D$ is well defined. We have $c_D>0$ exactly when $D$ divides $a$. Indeed
all the roots are integral precisely when $R/a$ has integral
coefficients, and $R$ is primitive.

Periodicity sends every root $\xi$ to a root $P_{k,W}(\xi)$ of
$R(B^kW,z)$. Monicity and integrality of $P_{k,W}$ multiply
each positive pole order by $d^k$. On the other hand the largest
pole order among all roots of $R(B^kW,z)$ is
$e_D(f^k)c_{f^kD}$, since the restriction of
$\operatorname{ord}_D$ under substitution by $B^k$ is
$e_D(f^k)\operatorname{ord}_{f^k D}$. Indeed on a chart of the
cone the homogeneous scaling factor is a unit at the generic
point of $D$. Thus
\[
 d^k Z\le (f^k)^*Z.
\]
The two sides have the same degree. Equality implies that $f^k$
permutes the components of $Z$. Replacing $k$ by a multiple
fixes each component, with ramification index $d^k$. In particular
\[
 a(B^kW)=u\,a(W)^{d^k}
\]
for a scalar $u$.

\smallskip\noindent\textit{Evaluation along the orbit.}
Over a fixed finite extension defining $R$, scale $R$ so that $a$
is primitive at a chosen extension of $v$. Then $u$ is a unit
by surjectivity of the reduction of $B^k$. For $0\le i<k$ we
have $a(B^i w)\ne0$, since otherwise the tail of the orbit of
$P$ would lie in a finite union of hypersurfaces. Take a primitive
representative $W$ of an inverse point of $P$ at depth $kn-i$.
Good reduction makes $B^{kn}W$ a unit multiple of $B^i w$, so
\[
 v(a(B^i w))=d^{kn}v(a(W)).
\]
The denominator of $v(a(W))$ is at most $e$ times the degree
of the fixed extension. Letting $n$ grow
gives $v(a(B^i w))=0$, hence $v(a(B^n w))=0$ for all $n$.
The remaining coefficients of $R(B^n w,z)$ have valuations
bounded below, while $v(P_{n,w}(z_0))=-bd^n$. For large $n$
the leading term has strictly smallest valuation, contradicting
the infinitely many visits to the hypersurface.
The converse follows by projection.
\end{proof}

\subsection*{Endomorphisms commuting with an iterate}
{\ESedit We specialize the base map to the Lattès blocks of
Section~\ref{sec:projective}. The bound \eqref{boundedlocal}
on their local degrees constrains a commuting map. A direction
depending on a scalar would inherit the growing ramification
of the scalar under iteration. Once each output direction
depends on a single input block, a polynomial fiber with a
wandering critical point determines the degree of the map.}

\begin{prop}\label{central}
Work over an algebraically closed field of characteristic zero
containing $\Q(i)$. Fix $m\ge1$, put $d=5^m$ and take a nonempty collection
of pairs $B_i=C^{r_i}D^{m-r_i}$ with distinct $0\le r_i\le m$.
Write $W=(U_i)_i$, $U_i=(x_i,y_i)$, $B(W)=(B_i(U_i))_i$ and
$L(W)=\sum_i c_i x_i^d$, where every $c_i$ is nonzero. Suppose
that zero has infinite orbit under $q(z)=z^d+c_1$, numbering
the pairs from one. Every endomorphism of degree greater than one
commuting with a positive iterate of
\[
 H[W:z]=[B(W):z^d+L(W)]
\]
is a positive iterate of $H$ followed by independent changes of
sign of the $y_i$.
\end{prop}

\begin{proof}
Write $H^a(W,z)=(B^a W,P_{a,W}(z))$ for the homogeneous lifts.
Then $P_{0,W}(z)=z$ and $P_{a+1,W}=P_{a,W}^d+L(B^aW)$.
Let $W_0$ have first block $(1,0)$ and all others zero, so
$BW_0=W_0$ and $P_{1,W_0}=q$. Each $B_i$ induces the Lattès map $b_i$ associated to
$a_i=\pi^{r_i}\pib^{m-r_i}$ on $E$.

\smallskip\noindent\textit{The block directions.}
Suppose $\Psi H^k=H^k\Psi$ with $k>0$ and $\deg\Psi=e>1$.
Write a homogeneous lift of $\Psi$ as $((A_i)_i,p)$.
The entries of each $A_i$ are coprime, since their common
zero locus is the inverse image of a codimension-two linear
space under a finite map. For $R_i=[A_i]$ we have
\[
 R_i(B^{kn}W,P_{kn,W}(z))=b_i^{kn}(R_i(W,z)).
\]
If $R_i$ varies with $z$ for generic $W$, the local degrees
at $z=\infty$ on the two sides are respectively at least
$d^{kn}$ and at most $2\deg_z R_i$ by \eqref{boundedlocal}.
Thus $R_i$ is independent of $z$. Now replace $U_s$ by $uU_s$.
The left side factors through $u^{d^{kn}}$ by homogeneity.
If $R_i$ varied with $u$, the same comparison at $u=0$ would
give $d^{kn}\le2\deg_u R_i$ for all $n$.

By coprimality, the pairs $A_i$ are independent of $z$ and
multihomogeneous in the blocks, since scaling a block preserves
each ratio. Thus $\Psi$ fixes the vertex and $p(0,1)\ne0$.
Scale the lift to make $p_W(z)=p(W,z)$ monic. The homogeneous
compositions differ by a scalar, which is one since both fix
$(0,1)$. Write $AW=(A_i(W))_i$. For $W\ne0$ we have $AW\ne0$,
since otherwise a root of $p_W$ would give a common zero.
On each block axis some $A_i$ is nonzero and hence, by
multihomogeneity, depends only on that block. There are as
many pairs as axes, so the assignment is a permutation.

\smallskip\noindent\textit{The last coordinate.}
We show that $p_W$ is the last coordinate of an iterate of $H$.
By commutation,
\begin{equation}\label{verticalidentity}
 p_{B^kW}\circ P_{k,W}=P_{k,AW}\circ p_W.
\end{equation}
Choose $j\ge0$ maximal with $p_W=h_W\circ P_{j,W}$ for a
polynomial $h_W$ in $W,z$, necessarily monic in $z$. Computing
$P_{j+k,W}$ in both orders and cancelling $P_{j,W}$ on the right
in \eqref{verticalidentity} gives
\begin{equation}\label{reducedvertical}
 h_{B^kW}\circ P_{k,B^jW}=P_{k,AW}\circ h_W.
\end{equation}
Maximality forces $h_W(0)=0$. For $\zeta^d=1$ the left side is
unchanged by $z\mapsto\zeta z$. Writing $P_{k,AW}=Q(z^d)$, we see that
$Q$ takes the same value at the monic polynomials $h_W(\zeta z)^d$
and $h_W(z)^d$. They coincide, since after factoring out their
difference the remaining factor has leading coefficient $\deg Q$.
If $h_W(0)\ne0$, the ratio $h_W(\zeta z)/h_W(z)$ is a $d$th
root of unity equal to one at zero. Then $h_W$ is a polynomial
in $z^d$, hence in $z^d+L(B^jW)$, contrary to maximality.

Specializing at $W_0$ preserves the degree by monicity and gives
$h\circ q^k=J\circ h$ with $h=h_{W_0}$ and $J=P_{k,AW_0}$.
For each root $\beta$ of $h$,
\[
              h(q^{kn}(\beta))=h(q^{kn}(0))=J^n(0).
\]
These values eventually avoid the critical values of $h$ since
zero wanders under $q$ and $h$ is finite. Comparing local degrees
at $\beta$ for large $n$ gives
\[
 d\ge e_\beta(q^{kn})=e_0(J^n)e_\beta(h)\ge d\,e_\beta(h).
\]
Indeed the only finite critical point of $q$ is zero, visited at
most once, and $J$ is a polynomial in $z^d$. Thus $\beta$ is
simple and $q^a(\beta)=0$ for some $a\ge0$. Now $h$ and
$h\circ q^a$ agree at the infinitely many points $q^{kn}(\beta)$,
so $a=0$ by degree. Hence zero is the only root of $h$ and it
is simple. Since $h_W$ is monic of the same degree and vanishes
at zero, $h_W(z)=z$. Thus $p_W=P_{j,W}$ and $e=d^j$ with $j\ge1$.

\smallskip\noindent\textit{Determining the iterate on each block.}
Equation~\eqref{reducedvertical} now reads
$P_{k,B^jW}=P_{k,AW}$. By the recurrence, the coefficient of
$z^{d^k-d}$ in $P_{k,W}$ is $d^{k-1}L(W)$. Thus
\begin{equation}\label{linkblocks}
                  L(AW)=L(B^jW).
\end{equation}
If $A_i$ depends on $U_s$, set the other blocks to zero
in \eqref{linkblocks} to get
\[
             (A_i)_1=\sigma_i(B_s^j)_1,\qquad c_i\sigma_i^d=c_s.
\]
Thus $R_i$ and $b_s^j$ have the same fiber over $0=[0:1]$.
We show that $R_i$ factors through $b_s^j$. On each irreducible component
of $b_s^j(x)=b_s^j(y)$ we have, for any multiple $n\ge j$ of $k$,
\[
 b_i^n(R_i(x))=R_i(b_s^n(x))=R_i(b_s^n(y))=b_i^n(R_i(y)).
\]
Each component maps onto the common value, so it meets the
fiber over zero, where $R_i(x)=R_i(y)=0$. Since $b_i^n$ is
unramified at zero, $b_i^n(u)-b_i^n(v)$ is $u-v$ times a unit
near $(0,0)$. Thus $R_i(x)=R_i(y)$ on each component.

By separability and equality of degrees, $R_i=M b_s^j$ for a
M\"obius transformation $M$ fixing zero. Cancelling $b_s^j$
gives $M b_s^k=b_i^k M$. Both iterates have critical values
$0,\infty,\pm\sqrt2$ by \eqref{boundedlocal}, since the
odd-degree isogenies permute $E[2]$ and every point of $E[2]$
also has preimages outside $E[2]$. In the reciprocal coordinate
$M$ is affine and permutes $\{0,\pm1/\sqrt2\}$. It fixes their
mean, so $M$ acts by a sign. Both signs commute with $b_s^k$,
so $b_i^k=b_s^k$. Since $x$ is the quotient by sign,
$a_i^k=\pm a_s^k$. The distinct $\pi$-valuations force $i=s$,
and then $\sigma_i^d=1$.

By coprimality $A_i=\sigma_i\iota_i B_i^j$, where $\iota_i$
changes at most the sign of the second coordinate. These signs
commute with the homogeneous lifts $C,D$. Thus $AB^k=B^kA$
gives $\sigma_i^{d^k}=\sigma_i$, forcing $\sigma_i=1$.
Conversely all the stated maps commute with $H$, and
$\Psi^2=H^{2j}$.
\end{proof}

\section{Counterexamples to dynamical Manin--Mumford}\label{sec:absolute}

Both here and in Zhang and Yang \cite[Theorem~1.1 and \S5]{ZY},
the construction starts with the Lattès maps induced by $2+i$
and $2-i$. Their quadric surface maps to a dynamically special
surface in an invariant hyperplane. In our degree-five example,
the plane and the quadric containing it share a rational point
with dense orbit in $\PP^4$.
Theorem~\ref{skew} describes the commuting endomorphisms explicitly,
and Corollaries~\ref{skewrational} and~\ref{rationalplane} give
the descent to $\Q$ and the arithmetic counts after descent.

{\ESedit The endomorphism $[C:C]$ preserves both the quadric $S$ and
the line $L_1$ in it. We first construct a counterexample on
the cone over $S$ for every pair of multipliers in
Theorem~\ref{main}. In degree five the cone over $L_1$ gives
a second counterexample for the same map.}

Take $m,r,s$ as in Theorem~\ref{main}. Write $d=5^m$, $W=(U_1,U_2)$,
$U_i=(x_i,y_i)$, and let
\[
 B(W)=(B_1(U_1),B_2(U_2))
     =(C^rD^{m-r}(U_1),C^sD^{m-s}(U_2)),\qquad
 L(W)=x_1^d+x_2^d.
\]
Thus $B$ induces $F_{r,s}$ on $\PP^3$. On $\PP^4$ set
\[
 H[W:z]=[B(W):z^d+L(W)],\qquad
 Z=\{x_1y_2=x_2y_1\},\qquad
 Q=[2:1:6:3:1/7].
\]
The last coordinate couples the two blocks. Over the fixed vector
$W_0=(1,0,0,0)$ it gives the polynomial $z^d+1$.

\Needspace{9\baselineskip}
\begin{theorem}\label{skew}
The degree-$d$ endomorphism $H$ is not postcritically finite.
The point $Q$ has Zariski-dense orbit and reduced inverse images,
and over $K=\Q(i)$ one has
\[
 N_n(H,Q;K)=N_n(H,Z;K)=(sn+1)((m-r)n+1).
\]
The irreducible quadric $Z$ is wandering and contains a dense set
of $H$-preperiodic points. Every endomorphism $\Psi$ of $\PP^4_\C$
of degree greater than one commuting with some positive iterate of
$H$ has the form
\[
 \Psi=\iota H^j,\qquad j\ge1,\qquad
 \iota[W:z]=[x_1:\epsilon_1 y_1:x_2:\epsilon_2 y_2:z],
 \quad \epsilon_i\in\{1,-1\}.
\]
In particular $\Psi^2=H^{2j}$. Thus $Z$ is not dynamically special,
contradicting \cite[Conjecture~1.2]{GT}.
\end{theorem}

\begin{proof}
By construction $H$ is a morphism. The hyperplane $z=0$ is
critical, since the derivative in the fiber direction vanishes
there. Its $a$th image meets the line over $[W_0]$ in a finite
set, since $F_{r,s}^a$ is finite and the vertex is totally
invariant. This set contains the $a$th iterate of zero under
$q(z)=z^d+1$. The iterates are distinct. Hence the images of
the critical hyperplane cannot comprise finitely many
hypersurfaces.

Since $Z$ is the cone over $S$, Proposition~\ref{cones} and
Theorem~\ref{main} give its counts and the density of its
preperiodic points. To apply Proposition~\ref{liftcounts} at
$Q$, we check unramifiedness at $7$ for the inverse points of
$P=[2:1:6:3]$. Both elliptic division fields are unramified
there by good reduction and degree prime to $7$. With
representatives primitive at $7$, the scalar equation in the proof
of Theorem~\ref{main} requires a $d^n$th root of a unit at $7$.
This too gives an unramified extension, since $7\nmid d$.
Proposition~\ref{liftcounts} with $b=e=1$ now gives the counts,
reducedness and density of the orbit of $Q$. In particular, $Z$
is wandering.

Apply Proposition~\ref{central} with both coefficients one.
Here $q^n(0)$ grows without bound in the real embedding, so
the proposition gives the stated formula and $\Psi^2=H^{2j}$.
As $Q\in Z$ has dense orbit, any $Y$ in the definition of
dynamical specialness must equal $\PP^4$. But preperiodicity of
$Z$ under $\Psi$ would imply it under $H^{2j}$, hence under $H$,
a contradiction.
\end{proof}

\Needspace{8\baselineskip}
\begin{cor}\label{skewrational}
Over $\Q$ there is a degree-five endomorphism of $\PP^4$ with
{\ESedit a quadric contradicting \cite[Conjecture~1.2]{GT}. The same
quadric gives counterexamples for two degree-$125$ maps over
$\Q$. These two maps have a common rational point on the
quadric whose forward orbit is dense and whose inverse
images are reduced under each map.}
Its level-$n$ Galois orbit counts are $1$ and $(n+1)(n+2)/2$,
respectively.
\end{cor}
\begin{proof}
Take $(m,r,s)=(1,1,0),(3,3,0),(3,2,1)$.
Extend the change of coordinates of Corollary~\ref{rational}
by the identity on $z$. Conjugation interchanges the two blocks
and fixes $L$, so the transformed maps are rational over $\Q$.
Explicitly, for the degree-five map put $U=X+iY$ for two
vectors $X,Y$ of length two. The new coordinates are the real
and imaginary parts of $C(U)$, taken coefficientwise, and
$z^5+2\operatorname{Re}(U_1^5)$, where $U_1$ denotes the first
entry of $U$. Denote this map by $H_{\Q}$. The quadric
becomes $Z_{\Q}=\{\det(X,Y)=0\}$.

For the last two maps take $[3w:-2w:1/7]$ with $w=(2,1)$.
The two scalars $3\pm2i$ are units at $7$, and the change of
coordinates is integral and invertible there. The same
unramifiedness argument as in Theorem~\ref{skew} applies over
$\Q(i)$ and descends to $\Q$ since $\Q(i)/\Q$ is unramified at
$7$. Proposition~\ref{liftcounts} with $b=e=1$ gives the result
from Corollary~\ref{rational}.
\end{proof}

\Needspace{13\baselineskip}
\subsection*{The plane in the quadric}
{\ESedit For the degree-five map the pullbacks of the quadric remain
irreducible. Passing to the cone over $L_1$ detects splitting
inside the quadric and gives Theorem~\ref{introplane}.}

\begin{cor}\label{rationalplane}
Let $X=(X_1,X_2)$ and $Y=(Y_1,Y_2)$. For the degree-five
endomorphism $H_{\Q}$ of $\PP^4$ in Corollary~\ref{skewrational},
consider the flag
\[
 A=[2:1:0:0:1/7]\ \in\ \Lambda=\{Y=0\}
 \ \subset\ Z_{\Q}=\{\det(X,Y)=0\}.
\]
The plane $\Lambda$ contains a dense set of preperiodic points
and is not dynamically special. The orbit of $A$ is Zariski dense
in $\PP^4$ and its inverse images are reduced. Over $\Q$ one has
\[
 N_n(H_{\Q},A;\Q)=N_n(H_{\Q},\Lambda;\Q)=n+1,\qquad
 N_n(H_{\Q},Z_{\Q};\Q)=1.
\]
\end{cor}
\begin{proof}
Under $[X:Y:z]\mapsto[X+iY:X-iY:z]$ the plane becomes the
cone over $L_1$ and $A$ lies above $P_1$. Take $m=1$ in
Proposition~\ref{line}. Its parametrization shows that the inverse
points of $P_1$ are unramified at $7$, since the $5^n$-division
points of $R$ and the $5^n$th roots of unity are unramified there.
This remains true in the rational coordinates, since $K/\Q$ is
unramified at $7$. Proposition~\ref{liftcounts} gives density of
the orbit of $A$, reducedness and one orbit above each base orbit.
Proposition~\ref{cones} gives dense preperiodic points on
$\Lambda$ and preserves the count for the line.

Over $K$ the orbits for both the line and the point are indexed
by the order of $\zeta$ in Proposition~\ref{line}. In the two
blocks the descent involution conjugates and interchanges entries.
It takes the parameter $\zeta$ to $\bar\zeta^{-1}$, preserving
its order. Thus none of the $n+1$ orbits merge over $\Q$.
The quadric has count one already over $K$ by Theorem~\ref{skew}.
Finally, by the same theorem every polarized endomorphism commuting
with an iterate of $H_{\Q}$ has a common iterate with it. Since
$A$ has dense orbit, no proper dynamically special subvariety
can contain $A$.
\end{proof}

\section{A non-isotrivial family with a moving line}\label{sec:relative}

\subsection*{The relative question}
{\ESedit The plane of Corollary~\ref{rationalplane} contains dense
preperiodic points. We now vary the map and choose a line
in the plane at each parameter. The resulting surface can
have dense preperiodic points even when the line over the
function field has none.

Let $S$ now denote a smooth irreducible complex quasi-projective
variety, and let $\Phi(s,x)=(s,f_s(x))$ be a family of endomorphisms
of $\PP^N$ of degree $d>1$. Fix an irreducible closed subvariety
$\mathcal X\subseteq S\times\PP^N$, flat and dominant over $S$.
We ask whether the pairs $(s,x)\in\mathcal X$ with $x$
preperiodic for $f_s$ are dense in $\mathcal X$. Asking for
a dense set of parameters at which a fiber}
is dynamically special is a different problem, studied for
tuples of rational maps in \cite{DMrelations}.

Write $dd^c=(i/\pi)\partial\bar\partial$, normalize
$\omega_{\rm FS}$ to give a line mass one and let $p_2$ be
projection onto $\PP^N$. The fibered Green current and the
Green rank \cite[\S\S1--2]{DM} are
\[
 T=\lim_{n\to\infty}d^{-n}(\Phi^n)^*p_2^*\omega_{\rm FS},
 \qquad
 \operatorname{rank}_{\Phi}(\mathcal X)
 =\max\{j:T^j\wedge[\mathcal X]\ne0\}.
\]
For a local homogeneous lift $F_s$ of $f_s$ and a local section
$v$ of the projective coordinates, a potential of $T$ is
$\lim_n d^{-n}\log\|F_s^n(v)\|$. It is continuous since
successive terms differ by $O(d^{-n})$ locally uniformly, by
compactness on the unit sphere.

Let $f$ be the endomorphism of $\PP^N$ induced by $\Phi$ over
$\overline{\C(S)}$. In the terminology of \cite[\S1]{DM},
a family $\mathcal Y$ is \emph{$\Phi$-special} if its generic
fiber $Y$ over this field lies in a subvariety $Z$ with
$f^k(Z)=Z$ for some $k>0$ and there is a polarizable endomorphism
$\Psi:Z\to Z$ commuting with $f^k|_Z$ for which $Y$ is preperiodic.
Here $\mathcal Y$ is irreducible and dominant over $S$ and may be
restricted to an open set on which it is flat. The auxiliary map
need only be defined on $Z$ itself. The relative special dimension is
\[
 r_{\Phi,\mathcal X}=\min_{\mathcal Y\supseteq\mathcal X}
  \{\dim\mathcal Y-\dim S:\mathcal Y\text{ is }\Phi\text{-special}\}.
\]
DeMarco and Mavraki \cite[Proposition~2.2 and Theorem~1.5]{DM}
prove that the rank is at most $r_{\Phi,\mathcal X}$ and that
equality implies density of preperiodic points in $\mathcal X$.
Their Conjecture~1.1 asks for the converse. Conjecture~1.3 asks
only that density imply $r_{\Phi,\mathcal X}\le\dim\mathcal X$.

Zhang and Yang \cite[Corollary~5.1]{ZY} disproved both assertions
when the base is a point. Their surface has dimension two and
lies in a preperiodic hyperplane, which realizes its special
dimension three. In Theorem~\ref{relative} the base is a curve
and the maps vary non-isotrivially. For the moving line the
total space still has dimension two, but the only special family
containing it is the ambient family. Thus the difference
$r_{\Phi,\mathcal L}-\operatorname{rank}_\Phi(\mathcal L)$ is
$2m$ for every $m\ge1$.

\subsection*{The family}
Let $m\ge1$, $d=5^m$, $N=2m+2$, and $S=\G_m$ with coordinate $t$.
Use the lifts $C,D$ of Section~\ref{sec:prelim}. For $U_i=(x_i,y_i)$,
$0\le i\le m$, and $W=(U_0,\ldots,U_m)$ put
\[
 B_i=C^iD^{m-i},\qquad B(W)=(B_i(U_i))_{i=0}^m,\qquad
 L_t(W)=t(x_0^d+x_m^d)+\sum_{0<i<m}x_i^d.
\]
Consider the family $\Phi$ on $S\times\PP^N$ with fiber maps
\[
 H_t[W:z]=[B(W):z^d+L_t(W)].
\]
{\ESedit For $m=1$ the two blocks occur in the order $D,C$. Exchanging
them gives the family of Section~\ref{sec:projection} and,
at $t=1$, the degree-five map of Section~\ref{sec:absolute}
before descent. Write $w=(x,y)$ and $W(w)=(w,\ldots,w)$.
Consider the plane and the family of lines}
\[
 \Lambda=\{[W(w):z]\},\qquad
 \mathcal L=\{(t,[W(w):z]):tz=y\}\subset S\times\Lambda.
\]
On $\Lambda$ the projection from the vertex $[0:1]$ has
image the diagonal line $\Delta=\{[W(w)]\}\subset\PP^{N-1}$.
We call $[w]$ the direction of a point away from the vertex. A direction is
\emph{torsion} if it is the $x$-coordinate of a torsion point on $E$.

\begin{theorem}\label{relative}
The family $\Phi$ is non-isotrivial. The plane $\Lambda$
contains dense preperiodic points in every fiber and over
$\overline{\C(t)}$. The surface $\mathcal L$ contains a dense
set of preperiodic points, although its generic line has no
preperiodic point over $\overline{\C(t)}$.
For $\mathcal X=S\times\Lambda$ and for $\mathcal X=\mathcal L$,
\[
 \operatorname{rank}_\Phi(\mathcal X)=2,
 \qquad r_{\Phi,\mathcal X}=2m+2.
\]
Thus both families contradict \cite[Conjectures~1.1 and~1.3]{DM}.
\end{theorem}

{\ESedit The assertion for $\mathcal L$ gives Theorem~\ref{introfamily}.
Already for $m=1$ the plane and line have codimensions two and
three in their smallest special ambient family over a curve.
In this case the change of coordinates in
Corollary~\ref{rationalplane} gives a model over $\Q$.}

\subsection*{The points over a fixed direction}
The preperiodic points of $B$ on $\Delta$ are precisely the
points of torsion direction. Indeed, the map with $C$ in every
block preserves $\Delta$ and commutes with $B$. A torsion
direction is preperiodic for this common map and hence for $B$,
since $B$ preserves the finite set on which two specified
iterates of the common map agree. Conversely, projecting to
the first block shows that a preperiodic direction lifts to
a preperiodic point for $[\pib^m]$, hence to a torsion point.
In particular all such directions over $\overline{\C(t)}$ are
constant. Proposition~\ref{cones} gives dense preperiodic
points on the cone $\Lambda$ in every fiber and over
$\overline{\C(t)}$.

The line $tz=y$ misses the vertex. In a finite torsion direction
take $w=(u,1)$ and put $z_0=1/t$. With $W_j=B^jW(w)$ the
homogeneous iterates have last coordinates
\begin{equation}\label{eq:fiberrec}
 z_{j+1}=z_j^d+L_t(W_j).
\end{equation}
Since $W_j$ is constant in $t$, the pole order at $t=0$ is
$d^j$. Two projective iterates could agree only up to a scalar
in $\C^\times$, which is impossible by the pole orders.
For $w=(1,0)$ the initial value is zero and
$z_{j+1}=z_j^d+2t+m-1$ has unbounded degree in $t$.
This proves the assertion over the function field.

{\ESedit The same pole that prevents a return over the function field
will force infinitely many returns after specialization.
We allow a finite cover of the parameter line so that the
argument also applies to a branch of a curve above a given
direction in Section~\ref{sec:verification}.}

\begin{lemma}\label{relspecialize}
Let $w$ be a fixed nonzero vector of torsion direction.
On a smooth projective curve with nonconstant function $t$,
start at $[W(w):z_0]$ with $z_0$ a rational function.
If the pole orders of the last coordinates $z_j$ of the
homogeneous iterates tend to infinity at one place, multiplying
by $d$ at each sufficiently late step, then infinitely many
points of the curve with $t\in\C^\times$ specialize to
preperiodic points.
\end{lemma}
\begin{proof}
Write $W_n=B^nW(w)$. For some $k>0$ and every large $n$
there are constants $\lambda_n\ne0$ with
$W_{n+k}=\lambda_nW_n$. The functions
\[
 R_n=\frac{z_{n+k}}{\lambda_n z_n}
\]
have degree tending to infinity. Indeed, if $z_n$ has pole
order $b_n$ at the specified place, then for large $n$ the
{\ESedit quotient has pole order $(d^k-1)b_n$. By Riemann--Hurwitz the
inverse image of the $d$th roots of unity contains at least
$(d-2)\deg R_n+2-2g$ distinct points, where $g$ is the genus
of the curve. Discard the poles of $z_0$ and the zeros and
poles of $t$, a fixed finite set. At each remaining solution
of $R_n=\zeta$ we have $z_{n+k}=\zeta\lambda_n z_n$, even if
both coordinates vanish. Since $\zeta^d=1$, homogeneity gives
$z_{n+k+1}=\lambda_n^d z_{n+1}$ and
$W_{n+k+1}=\lambda_n^d W_{n+1}$. The two projective
iterates therefore agree.}
\end{proof}

Taking $z_0=1/t$ on the parameter line gives infinitely many
preperiodic points over each finite torsion direction. The
corresponding sections of $\mathcal L$ are distinct curves,
so these points are dense in the surface.

\subsection*{The smallest special ambient family}
{\ESedit To compute the special dimension we first isolate a polynomial
fiber. Let $W_*$ have first block $(1,0)$ and all others zero.
Then $B(W_*)=W_*$, and above $[W_*]$ the polynomial is $z^d+t$.
A fixed point $v$ satisfies $v-v^d=t$ and gives the nonconstant
tangent eigenvalue $dv^{d-1}$ along this line. The fixed locus of a}
polarized endomorphism is finite, so a map defined over $\C$
has only constant eigenvalues at its fixed points, even after
base change. Thus no projective change of coordinates over
$\overline{\C(t)}$ conjugates $H_t$ to a constant map.

The orbit of zero under $z^d+t$ has unbounded degree in $t$.
{\ESedit Applying Proposition~\ref{central} with $U_0$ as its first block
and $c_1=t$ gives $\Psi^2=H_t^{2j}$ for some $j\ge1$}
whenever $\Psi$ is a polarized endomorphism of $\PP^N$ over
$\overline{\C(t)}$ commuting with a positive iterate of $H_t$.

The forward images of $\Delta$ under $B$ have dense union.
Indeed, the quotient of two distinct multipliers is a nonzero
power of $\pi/\pib$, and $[W(2,1)]$ has dense orbit by
Proposition~\ref{blocks}. This also proves density of the
union of the images of the plane. To pass from the plane to
the line, we use the pole in the fiber coordinate once more.

\begin{lemma}\label{densecurve}
Let $k$ be an algebraically closed extension of $\C$, with $t$
transcendental over $k$, and let $V\subset\Lambda_{\overline{k(t)}}$
be an irreducible curve dominating the direction line. Write its
generic point as $[W(u,1):z_0]$ with $z_0$ algebraic over $k(u,t)$.
If $v(z_j)\to-\infty$ in \eqref{eq:fiberrec} for a valuation of
$k(u,t,z_0)$ trivial on $k(u)$, then the forward images of $V$
have dense union in $\PP^N_{\overline{k(t)}}$.
\end{lemma}
\begin{proof}
Suppose a nonzero homogeneous polynomial over $\overline{k(t)}$
vanishes on every forward image of the curve. Its leading
coefficient in the last variable is nonzero at $B^jW(u,1)$
for infinitely many $j$, since the images of $\Delta$ remain
dense after deleting any finite initial segment. Extend $v$
to a field containing the coefficients. All nonzero coefficients
after evaluation at $B^jW(u,1)$ have valuations bounded above
and below independently of $j$. Indeed they lie in the fixed
finite-dimensional $k(u)$-span of the coefficients, and
elements of distinct valuation are linearly independent over
a trivially valued field. For large $j$ in this subsequence
the leading term at $z_j$ therefore has strictly smaller
valuation than every other term. This proves density.

\end{proof}

Taking $z_0=1/t$ and $v$ the valuation at $t=0$ shows that
the images of the generic moving line have dense union.
If a $\Phi$-special family contains $\mathcal L$, the periodic
subvariety $Z$ in its definition contains the generic curve.
Finitely many images of $Z$ contain the dense union just proved,
so $Z=\PP^N$. Its auxiliary endomorphism then satisfies
$\Psi^2=H_t^{2j}$. Thus the generic fiber of the containing
family is preperiodic for $H_t$. Since finitely many images
of that fiber contain the same dense union, its dimension is $N$.
This gives
$r_{\Phi,\mathcal L}=N$. The same holds for $S\times\Lambda$ by
inclusion.

\subsection*{The Green current on the plane}
For fixed maps the fibration formula below is due to Dupont and
Taflin \cite[Theorem~1.1]{DT}. We need its counterpart on the
total space, with the parameter allowed to vary. Off the vertex
use local homogeneous lifts and let $G$ and $G_B$ be the escape
rates of $H_t$ and $B$, respectively. In these frames
\[
 G(t,W,z)=\lim_{n\to\infty}d^{-n}
        \log\max\{\|B^nW\|,|z_n|\},\qquad
 G_B(W)=\lim_{n\to\infty}d^{-n}\log\|B^nW\|.
\]
On $\{G>G_B\}$ the last coordinate eventually dominates the
blocks uniformly on compact sets, so $G$ is a locally uniform
limit of the pluriharmonic functions $d^{-n}\log|z_n|$.
Near the vertex, in the frame $z=1$, the function $G$ stays
continuous while $G_B$ tends to $-\infty$. Thus $T=dd^c G$
vanishes near the vertex as well. Since $G\ge G_B$, we have
$(G-G_B)T=0$ off the vertex. Applying $dd^c$ gives
\begin{equation}\label{eq:slice}
 T^2=T\wedge dd^cG_B.
\end{equation}
The same computation holds on smooth subvarieties, by continuity
of the local potentials \cite{BT}.

On $S\times\Lambda$ away from the vertex, $dd^cG_B$ is the
pullback under the direction map of a probability measure $\mu$
on $\PP^1$, the restriction of the base Green current to $\Delta$.
It has continuous potentials and no atoms. Its pullback has square
zero, so \eqref{eq:slice} gives $T^3=0$ on the plane family.
On a fixed plane the square of $T$ has mass one by the
hyperplane class. Hence the rank on $S\times\Lambda$ is two.

For a surface in $S\times\Lambda$, take a smooth chart with
coordinates $(u,v)$ where $u$ is the direction. The right-hand
side of \eqref{eq:slice} integrates the slice $dd^c_v G$ against
$\mu(u)$. This follows by testing $dd^c(G\,dd^cG_B)$ against
a smooth function and applying Fubini. On $\mathcal L$ the
coordinate $v$ is $t$. For every finite $u$, the subharmonic
function $G(t,W(u,1),1/t)$ is bounded below by $G_B(W(u,1))$
and tends to infinity as $t\to0$. Indeed
\[
 G(t,W(u,1),1/t)=-\log|t|+G(t,tW(u,1),1),
\]
and the last term extends continuously across zero, since
$H_t$ remains an endomorphism there. A harmonic function bounded
below on a punctured compact curve must be constant, as its
negative extends subharmonically across the punctures. Thus the
slice is nonzero for every finite $u$. Since $\mu$ has no atom
at infinity, $T^2\wedge[\mathcal L]\ne0$. This proves the two
rank assertions and completes the proof of Theorem~\ref{relative}.

\subsection*{Inverse images on the moving line}
{\ESedit For $m=1$ the moving line also determines the arithmetic
count at a point. The point and the plane have the same count,
so specialization forces the intervening line to have that
count as well. This holds over the function field and at
infinitely many rational parameters.}

\begin{cor}\label{relcounts}
Take $m=1$ in the rational coordinates of Corollary~\ref{rationalplane}.
For the parameter $t$ over $\Q(t)$, or for any $t\in\Q^\times$
with $v_7(t)=1$ over $\Q$, put
\[
 A_t=[2:1:0:0:1/t],\qquad
 \mathcal L_t=\{Y=0,\ tz=X_2\},\qquad \Lambda=\{Y=0\}.
\]
Over the indicated field $F$, the point $A_t$ has dense orbit
and reduced inverse images, and
\[
 N_n(H_t,A_t;F)=N_n(H_t,\mathcal L_t;F)
             =N_n(H_t,\Lambda;F)=n+1.
\]
\end{cor}
\begin{proof}
Projection onto the first four coordinates gives the point and
line of Corollary~\ref{rationalplane}. Their counts remain $n+1$
over $\Q(t)$ by pure transcendence, and taking the cone preserves
the line count. The projected point has dense orbit. Its inverse
points are unramified at $7$ by the same corollary and at $t=0$
because they are constant. At the indicated place the last
coordinate $1/t$ has valuation $-1$. Proposition~\ref{liftcounts}
therefore gives density, reducedness and the count for $A_t$.
Finally both inclusions $A_t\in\mathcal L_t\subset\Lambda$
are inclusions in smooth linear spaces. Lemma~\ref{specialization}
gives
\[
 n+1=N_n(H_t,\Lambda;F)\le N_n(H_t,\mathcal L_t;F)
 \le N_n(H_t,A_t;F)=n+1.\qedhere
\]
\end{proof}

\clearpage
\part{Towards a new formulation of dynamical Manin--Mumford}\label{part:questions}

\section{Preperiodic points and the Green rank}\label{sec:rank}

{\ESedit In Theorem~\ref{relative} the plane containing the moving
line has dimension equal to the Green rank of the line.
The plane fails the specialness condition of DeMarco and
Mavraki, yet its generic fiber contains dense preperiodic
points. We ask whether this last property alone gives an
upper bound for the rank.}

Return to the general family $\Phi$ over $S$ at the beginning of
Section~\ref{sec:relative}. Write $f$ for the induced map on
$\PP^N$ over $\overline{\C(S)}$, and let $X$ be an irreducible
component of the generic fiber of $\mathcal X$ over this field.
Define
\[
 r_{\rm pp}(\mathcal X)=
 \min\{\dim Y:X\subseteq Y\subseteq\PP^N_{\overline{\C(S)}},\
          Y\text{ irreducible with dense preperiodic points}\}.
\]
The components are conjugate over $\C(S)$, so the minimum
is independent of the choice of $X$.
The ambient space qualifies by \cite[Theorem~5.1]{Fak}.

\begin{prop}\label{genericrank}
For every irreducible closed $\mathcal X\subseteq S\times\PP^N$
flat and dominant over $S$,
\[
 \dim_S\mathcal X\ \le\ \operatorname{rank}_{\Phi}(\mathcal X)
 \ \le\ r_{\rm pp}(\mathcal X)\ \le\ r_{\Phi,\mathcal X}.
\]
\end{prop}

{\ESedit Only the density of preperiodic points on $Y$ enters the
middle inequality. For $r=\dim Y$ we show that the degree
of the graph of the $n$th iterate over the whole base is
$O(d^{nr})$, the order of growth on the generic fiber.
Bounded heights control the intersection number obtained by
cutting the base down to a curve. Log concavity then bounds
the degree over the whole base.}

\begin{proof}
The lower bound follows by restriction to a general fiber, where
the top power in the fiber dimension has positive mass
\cite[Proposition~2.2]{DM}. For the last inequality, take a
$\Phi$-special family containing $\mathcal X$. Each component
of its generic fiber over $\overline{\C(S)}$ is preperiodic
under the auxiliary map $\Psi$, since the whole fiber has finite
orbit and $\Psi$ is finite. The component containing $X$ has
dense $\Psi$-preperiodic points by \cite[Theorem~5.1]{Fak}
applied to a periodic image. The commuting iterate of $f$
preserves each finite set $\{z:\Psi^a(z)=\Psi^b(z)\}$,
$a>b\ge0$, on the periodic ambient variety. Hence all these
points are $f$-preperiodic.

\smallskip\noindent\textit{Reduction to the containing variety.}
If $S$ is a point, the middle inequality follows by dimension. In general
it suffices to work after a generically
finite base change and on a dense open. Indeed on the finite
\'etale locus the potentials pull back, and the wedge products
have no mass on proper algebraic subsets. Here and below we
use Bedford--Taylor theory \cite{BT} on a resolution, pushing
down by the projection formula. The no-mass assertion for
lower powers follows by taking their trace against a smooth
positive form in a chart.

Choose $Y$ realizing $r=r_{\rm pp}(\mathcal X)$ and make the base
change so that $X,Y$ are defined over the function field.
We can take a Galois extension defining all the components of
the geometric generic fiber. It suffices to prove vanishing on
the closure of $X$ and repeat the argument for each conjugate.
Write $\mathcal Y$ for the closure of $Y$ over the open base.
We will prove $T^{r+1}\wedge[\mathcal Y]=0$ by estimating the
degrees of the graphs of the iterates, then restrict to the closure
of $X$. The estimates are related
to the height and degree formulas of Gauthier and Vigny
\cite[Theorem~B and Corollary~1.7]{GV}.

\smallskip\noindent\textit{Degree of the graph.}
Choose a smooth projective compactification of the new base of
dimension $b>0$ with a very ample class $D$. On the closure of
the graph of $(s,y)\mapsto (s,f_s^n(y))$ for $(s,y)\in\mathcal Y$,
write $H_0,H_n$ for the hyperplane classes from the source and
target, and $D$ also for its pullback. Put
\[
 L_n=H_0+H_n+D,\qquad a_i=L_n^{r+i}D^{b-i}\quad(0\le i\le b).
\]
On the generic graph $L_n$ restricts to $(1+d^n)H_0$, so its
degree there is $\delta_n=(1+d^n)^r\deg(Y)$ and
$a_0=\deg(D^b)\delta_n$.

For the model height defined by $L_n$ and the base polarization
$D$, the height of the point corresponding to $y$ is
\[
 h_D(y)+h_D(f^n(y))+\deg(D^b),
\]
where $h_D$ is the ordinary function-field height. Indeed each
summand is obtained by intersecting the closure of the point
with the corresponding class and $D^{b-1}$, then dividing by
the degree of the point over the function field. If $y$ is
preperiodic this sum is bounded by a constant $C$ independent
of $y$ and $n$, since $h_D-\widehat h_f$ is bounded \cite{CS}.
Such points are dense by the choice of $Y$. The model class
$L_n$ is nef and its restriction to the generic fiber is ample.
The height of the generic graph is $a_1$ in this normalization.
Indeed, a general complete intersection of $b-1$ members of
$|D|$ avoids the nonflat locus, since the integral graph is
flat over every codimension-one point of the smooth base.
The function-field fundamental inequality
\cite[Propositions~5.10--5.11, $\epsilon=0$]{Gub} gives
\[
 a_1\le (r+1)C\delta_n.
\]
By the Hodge index theorem on complete intersection surfaces,
$a_i^2\ge a_{i-1}a_{i+1}$. Applying this first to ample classes
on a resolution and passing to the limit gives
\[
 L_n^{r+b}=a_b\le a_1^b/a_0^{b-1}=O(d^{nr}).
\]

All three summands of $L_n$ are nef. Consequently
\[
 0\le d^{-n(r+1)}H_n^{r+1}(H_0+D)^{b-1}
 \le d^{-n(r+1)}L_n^{r+b}=O(d^{-n}).
\]
On the open graph the middle intersection bounds the mass of
the $(r+1)$st power of the normalized pullback of the
Fubini--Study form, measured against a product K\"ahler form
in $H_0+D$. Local uniform convergence of potentials now gives
$T^{r+1}\wedge[\mathcal Y]=0$ by Bedford--Taylor convergence.

\smallskip\noindent\textit{Restriction to the given family.}
It remains to pass from $\mathcal Y$ to the closure of $X$.
On a resolution of $\mathcal Y$ the pulled-back current has
vanishing $(r+1)$st power off the exceptional set and hence
everywhere, since this power gives no mass to that set. On a
coordinate submanifold the restriction of a continuous
plurisubharmonic potential has the same vanishing. Indeed
on parallel slices this holds almost everywhere by integrating
against volume in the transverse variables, first for smooth
approximations and then by local uniform convergence. Continuity
of the slice products gives it on the given slice. Apply this
on the smooth locus of a subvariety of the resolution mapping
generically finitely onto the closure of $X$, obtained by cutting a
dominating component with general hyperplanes. Pushing down
proves the result.
\end{proof}

{\ESedit For the moving line the middle inequality is sharp. The plane
realizes $r_{\rm pp}(\mathcal L)=2$, and variation in $t$
supplies the second unit of rank.}

\begin{question}\label{ppq}
Does $\mathcal X$ contain a Zariski-dense set of
$\Phi$-preperiodic points if and only if
$\operatorname{rank}_{\Phi}(\mathcal X)=r_{\rm pp}(\mathcal X)$?
\end{question}

If the generic fiber already has dense preperiodic points,
their closures give density in the total space, and both
bounds on the rank coincide with the fiber dimension. Over
a point the proposed equivalence holds by definition. Thus
the question concerns the contribution of the parameter
directions when the preperiodic points of the generic fiber
are sparse.

\section{Equivariantly special subvarieties}\label{sec:eq}

{\ESedit The definition of $r_{\rm pp}$ leaves an absolute problem.
How can one recognize the varieties with dense preperiodic
points over $\overline{\C(S)}$? In our example, a commuting
endomorphism preserves the line of directions. The plane
inherits density from this line through the two projections
of the graph in \eqref{eq:graph}. We allow this passage between
dynamical systems in the definition of specialness.}

\Needspace{10\baselineskip}
\begin{definition}\label{eqclass}
Fix an algebraically closed field of characteristic zero. For
each polarized endomorphism $f$ of a projective variety $X$, write
$\mathscr E(X,f)$ for the class of \emph{equivariantly special}
irreducible closed subvarieties. We take the smallest collection
of such classes, as $(X,f)$ varies, satisfying the following rules.

\nopagebreak\smallskip\noindent\emph{Preperiodicity and commuting endomorphisms.}\nopagebreak
\begin{itemize}
\item[(S1)] Every $f$-preperiodic subvariety belongs to $\mathscr E(X,f)$.
\item[(S2)] Let $Z\subseteq X$ satisfy $f^k(Z)=Z$ for some $k\ge1$.
If $h:Z\to Z$ is polarized and commutes with $f^k|_Z$, then
$\mathscr E(Z,h)\subseteq\mathscr E(X,f)$.
\end{itemize}

\noindent\emph{Passage under semiconjugacy.}
Let $\sigma:X\to Y$ be a morphism of projective varieties
intertwining polarized endomorphisms $f,g$, so that
\[
 \begin{tikzcd}[column sep=3.6em,row sep=1.7em]
 X\arrow[r,"f"]\arrow[d,"\sigma"']& X\arrow[d,"\sigma"]\\
 Y\arrow[r,"g"']&Y
 \end{tikzcd}.
\]
\begin{itemize}
\item[(S3)] If $V\in\mathscr E(X,f)$, then
$\sigma(V)\in\mathscr E(Y,g)$.
\item[(S4)] Suppose $\sigma$ is surjective and its fibers are
pure of the same dimension. For $W\in\mathscr E(Y,g)$, every
irreducible component of $\sigma^{-1}(W)$ dominating $W$ belongs
to $\mathscr E(X,f)$.
\end{itemize}
\end{definition}

Equivalently, one starts with a preperiodic subvariety of some
polarized system and applies finitely many of (S2)--(S4).
Indeed the classes obtained by finite sequences already satisfy
all four rules, and any collection satisfying the rules must
contain them. In particular (S1) followed by (S2) includes
specialness in the sense of Section~\ref{sec:relative}. After
a passage to a different system one may again use a commuting
endomorphism there.

\begin{prop}\label{eqdensity}
Every member of $\mathscr E(X,f)$ contains a Zariski-dense set
of $f$-preperiodic points.
\end{prop}
\begin{proof}
We argue by induction on the length of such a sequence. For (S1), a return
map on a periodic subvariety is polarized.
Its periodic points are dense by \cite[Theorem~5.1]{Fak}.
A finite iterate mapping a preperiodic variety onto a periodic one
pulls this set back to a dense set of preperiodic points.

{\ESedit For (S2), the map $f^k|_Z$ preserves each set
$\{z\in Z:h^a(z)=h^b(z)\}$ with $a>b\ge0$. Each is the
inverse image under $h^b$ of the finite fixed locus of
$h^{a-b}$ (Section~\ref{sec:splitting}). Hence every
$h$-preperiodic point is $f$-preperiodic. Equivariance gives
(S3) directly.}

For (S4), let $y$ be a $g$-preperiodic point. The fibers over
its finite orbit have only finitely many irreducible components
in all. Since $f$ is finite and all components have the same
dimension, each maps onto a component of the next fiber. All these components
are therefore $f$-preperiodic, and (S1) applies to each of them.

Now let $V$ be a component of $\sigma^{-1}(W)$ dominating $W$.
Given a nonempty open subset of $V$, remove the other components
of $\sigma^{-1}(W)$ from it. This leaves a nonempty open subset $U$
of $\sigma^{-1}(W)$. By Chevalley's theorem $\sigma(U)$ contains a
dense open subset of $W$, hence a $g$-preperiodic point $y$.
The open set $U\cap\sigma^{-1}(y)$ in that fiber therefore contains
an $f$-preperiodic point.
\end{proof}

A subvariety dominating $W$ may be strictly smaller than a
component of its inverse image. Under coordinatewise squaring on
$(\PP^1)^2$, the curve $\PP^1\times\{2\}$ projects onto the
first factor but has no preperiodic points.

\begin{conjecture}[Absolute dynamical Manin--Mumford]\label{absoluteeq}
If an irreducible subvariety $V\subseteq X$ contains a Zariski-dense
set of $f$-preperiodic points, then $V\in\mathscr E(X,f)$.
\end{conjecture}

For the diagonal of Section~\ref{sec:tangent} we may start
with $D_E$, which is invariant under $([\pi],[\pi])$, apply
(S2) with the commuting map $([\pi],[\pib])$, and take the image
under $q\times q$ by (S3). This construction is unaffected by
the behavior of the quotient on tangent spaces.

\subsection*{The two projections of a graph}
For the rational projection from the vertex, the two morphisms
in \eqref{eq:graph} give an explicit sequence of operations
in Definition~\ref{eqclass}.

\begin{cor}\label{coneseq}
In the setting of Proposition~\ref{cones}, if
$Y\in\mathscr E(\PP^N,f)$, then its cone $\widetilde Y$
belongs to $\mathscr E(\PP^{N+1},H)$.
\end{cor}
\begin{proof}
The bundle $p_2$ has integral fibers of dimension one.
Apply (S4) to $p_2$ and then (S3) to $p_1$. The resulting
variety is $p_1(p_2^{-1}(Y))=\widetilde Y$.
\end{proof}

For instance, $[C:C]$ preserves $L_1$ and commutes with $[C:D]$.
Rules (S1) and (S2) place $L_1$ in the class for $[C:D]$, and
Corollary~\ref{coneseq} gives the plane in
Corollary~\ref{rationalplane}. The same argument gives the
quadric of Theorem~\ref{skew} since $[C:C]$ preserves $S$ and
commutes with every $F_{r,s}$. In both examples the auxiliary
endomorphism acts on $\PP^3$, while the subvariety whose points
it explains lies in $\PP^4$.

\section{Relative dynamical Manin--Mumford}\label{sec:relativeeq}

For a family $\mathcal X$ as in Section~\ref{sec:rank}, use
equivariantly special varieties as the containing varieties
on the generic fiber. With $X$ again one component of that
fiber over $\overline{\C(S)}$, put
\[
 r_{\rm eq}(\mathcal X)=
 \min\{\dim Y:X\subseteq Y,\ Y\in\mathscr E(\PP^N,f)\}.
\]
The minimum exists by (S1) and is independent of $X$ because
conjugation preserves the four rules. By Proposition~\ref{eqdensity},
 $r_{\rm pp}\le r_{\rm eq}$. For a $\Phi$-special family
containing $\mathcal X$, any component of its geometric generic
fiber containing $X$ is preperiodic for the auxiliary map on $Z$.
Rules (S1) and (S2) give $r_{\rm eq}\le r_{\Phi,\mathcal X}$.
Together with Proposition~\ref{genericrank} this yields
\begin{equation}\label{eqbounds}
 \dim_S\mathcal X\le \operatorname{rank}_{\Phi}(\mathcal X)
 \le r_{\rm pp}(\mathcal X)\le r_{\rm eq}(\mathcal X)
 \le r_{\Phi,\mathcal X}.
\end{equation}

\begin{conjecture}[Relative dynamical Manin--Mumford]\label{relativeeq}
The $\Phi$-preperiodic points are Zariski dense in $\mathcal X$
if and only if
$\operatorname{rank}_{\Phi}(\mathcal X)=r_{\rm eq}(\mathcal X)$.
\end{conjecture}

If $S$ is a point, then $\operatorname{rank}_{\Phi}(\mathcal X)
=\dim X$ by \cite[Lemma~2.1]{DM}. In this case
$r_{\rm eq}=\dim X$ precisely when $X\in\mathscr E(\PP^N,f)$.
Thus Conjecture~\ref{relativeeq} specializes to
Conjecture~\ref{absoluteeq} for endomorphisms of complex
projective space. For an arbitrary base, if
Conjecture~\ref{absoluteeq} holds for the induced endomorphism
over $\overline{\C(S)}$, then every variety in the minimum
defining $r_{\rm pp}$ belongs to $\mathscr E(\PP^N,f)$.
Consequently $r_{\rm pp}=r_{\rm eq}$, and
Question~\ref{ppq} and Conjecture~\ref{relativeeq} give the
same criterion.

{\JXedit
\subsection*{Non-exceptional split maps}
On $(\PP^1)^k$ we use the same definitions with the product
polarization $\mathcal O(1,\ldots,1)$. For a split family
$\Phi=(f_1,\ldots,f_k)$ of common degree the Green current is
$\sum_i p_i^*T_{f_i}$, where $p_i$ projects to the $i$th
factor over $S$ \cite[\S1.4]{JX}. We use non-exceptional in
the sense of \cite[\S1.3]{JX}. In particular, this excludes
the Lattès maps used in Section~\ref{sec:relative}.

\begin{cor}[Consequence of Ghioca--Nguyen--Ye and Ji--Xie]\label{splitcomparison}
Let $S$ be a smooth irreducible complex quasi-projective variety
and let $\Phi$ be an algebraic family as above of degree $d>1$.
Suppose that each coordinate map is non-exceptional over
$K=\overline{\C(S)}$. Then Conjecture~\ref{absoluteeq} holds
for the induced map $f$ on $(\PP^1_K)^k$. For every irreducible
closed $\mathcal X\subseteq S\times(\PP^1)^k$ flat and dominant
over $S$ one has
\[
 r_{\rm pp}(\mathcal X)=r_{\rm eq}(\mathcal X)=r_{\Phi,\mathcal X}.
\]
The $\Phi$-preperiodic points are dense in $\mathcal X$ if and
only if its Green rank equals this common value.
\end{cor}
\begin{proof}
For an irreducible subvariety $V$ of $(\PP^1_K)^k$ we have
\[
 V\text{ preperiodic}\ \Longrightarrow\
 V\in\mathscr E((\PP^1_K)^k,f)\ \Longrightarrow\
 V\text{ contains dense preperiodic points}
\]
by (S1) and Proposition~\ref{eqdensity}. The last condition
implies the first by \cite[Theorem~1.1]{GNY}. We may apply
the complex theorem over $K$ since $K$ and $\C$ are isomorphic
as abstract fields, both algebraically closed of characteristic
zero and of the same transcendence degree over $\Q$.

Thus both minima on the generic fiber are the least dimension
of a preperiodic variety containing a chosen component $X$ of
$\mathcal X_K$. This is the dynamical rank of Ji and Xie
\cite[\S1.4]{JX}. Indeed, each component of the generic fiber
of a preperiodic family is preperiodic by finiteness of $f$.
Conversely, a preperiodic $V$ containing $X$ is defined over a
finite extension of $\C(S)$. The union of its conjugates
descends to an irreducible subvariety over $\C(S)$. Its closure
contains $\mathcal X$, has relative dimension $\dim V$ and
is preperiodic since $f$ commutes with conjugation. Every such family is $\Phi$-special, and each component
of the generic fiber of a $\Phi$-special family belongs to
$\mathscr E$ by (S1) and (S2). This proves the equality of the
three minima. The density criterion follows from
\cite[Theorem~1.4]{JX}.
\end{proof}

Each coordinate projection $p_i$ intertwines $f$ and $f_i$
and has fibers $(\PP^1_K)^{k-1}$. Ji and Xie \cite[\S1.3]{JX}
also consider two active, dynamically related marked points.
After finite base change an iterate of the pair lies on a
periodic curve $C\subseteq(\PP^1_K)^2$ projecting onto both
factors. For a period $a$ and $F=(f_i\times f_j)^a|_C$ we have
\[
 (\PP^1_K,f_i^a)\ \xleftarrow{\ p_i\ }\ (C,F)\
 \xrightarrow{\ p_j\ }\ (\PP^1_K,f_j^a).
\]
The restriction of $\mathcal O(1,1)$ polarizes $F$ with
multiplier $d^a$. The projections from $C$ are finite
and surjective, with pure zero-dimensional fibers. Thus (S3)
and (S4) apply both to the product projections and to these
curve projections. In particular, $p_j(p_i^{-1}(x))$ consists of
$f_j$-preperiodic points whenever $x$ is $f_i$-preperiodic.}

{\ESedit
\subsection*{Changing the last coordinate}
{\JXedit When $r_{\rm eq}=r_{\Phi,\mathcal X}$, rank equality
implies density by \cite[Theorem~1.5]{DM}. To see what happens when the two
dimensions differ, fix the moving line $tz=y$ and the blocks
$B$ of Section~\ref{sec:relative}. Compare the two families}
\[
 H_*[W:z]=[B(W):z^d],\qquad
 H_t[W:z]=[B(W):z^d+L_t(W)].
\]
In both cases the map acting by $C$ on every block commutes
with $B$ and preserves the diagonal line $\Delta$. By (S1),
(S2) and Corollary~\ref{coneseq}, its cone $\Lambda$ is
equivariantly special for both systems.

For the constant family $H_*$, the commuting map extends by
$z^5$ to an endomorphism preserving $\Lambda$. Thus the plane
is special in the sense of DeMarco and Mavraki as well.
Forgetting $t$ identifies the open $yz\ne0$ of $\mathcal L$
with the same open of $\Lambda$, with inverse $t=y/z$.
The Green current there is pulled back from the plane.
Its square on the plane has mass one by the hyperplane class
and gives no mass to the omitted curves \cite{BT}. Hence the
rank is two, and \eqref{eqbounds} forces all three upper
bounds to equal two.

For $H_t$, Theorem~\ref{relative} gives rank two and relative
special dimension $2m+2$. The equivariantly special plane
still bounds $r_{\rm eq}$ by two. We obtain the following
values on $\mathcal L$, writing $\Phi$ for the family in each row.
\[
\begin{array}{@{}lcccc@{}}
\toprule
 & \operatorname{rank}_{\Phi}(\mathcal L)
 & r_{\rm pp}(\mathcal L) & r_{\rm eq}(\mathcal L) & r_{\Phi,\mathcal L}\\
\midrule
H_* & 2&2&2&2\\
H_t & 2&2&2&2m+2\\
\bottomrule
\end{array}
\]
The preperiodic points are dense in both surfaces, by
\cite[Theorem~1.5]{DM} for $H_*$ and by Theorem~\ref{relative}
for $H_t$. For the full plane family the entries are the same,
since its relative dimension is already two and it contains
$\mathcal L$.}

\section{A relative criterion for polynomial extensions}\label{sec:directions}

{\ESedit The moving line selects one point over each direction. More
generally a subvariety of a cone may select finitely many.
Once a torsion direction reaches its eventual cycle, the
return map on the corresponding line is a polynomial in one
variable. We use Betti coordinates
to detect the contribution of this polynomial to the Green
rank when an abelian scheme parametrizes the directions.}

Let $S$ be a smooth irreducible complex quasi-projective variety.
Consider algebraic families $\Phi$ on $\PP^N$ and $\Psi$ on
$\PP^{N+1}$, with fiber maps
\[
 f_s[W]=[B_s(W)],\qquad
 H_s[W:z]=[B_s(W):p_s(W,z)].
\]
The forms have degree $d>1$ and $p_s$ is monic in $z$.
Write $o=[0:\cdots:0:1]$ and $\pi[W:z]=[W]$ away from $o$.
Let $\mathcal U\subset S\times\PP^{N+1}$ be irreducible, closed,
flat and dominant over $S$, distinct from the vertex section.
Let $\mathcal X\subset S\times\PP^N$ be the closure of its image
under $(s,y)\mapsto(s,\pi(y))$. Put
\[
 K=\overline{\C(S)},\qquad h=\dim_S\mathcal X.
\]
Choose a component $U$ of $\mathcal U_K$ and let $X$ be the
closure of its projection. All minima for $\mathcal U$ refer to
$\Psi$, and those for $\mathcal X$ to $\Phi$.

\subsection*{Betti coordinates on the directions}
Let $\mathcal B\to S$ be an abelian scheme of relative dimension $h$.
Over a small simply connected analytic open in $S$, a choice of
periods identifies $\mathcal B$ real analytically with a product
with $\mathbb R^{2h}/\Z^{2h}$. Denote the second projection by $b$.
Its fibers are holomorphic sections, since a fixed real linear
combination of the periods varies holomorphically. In particular
the rational values of $b$ give the torsion sections.

For the alternating form $E$ on the lattice of a polarization, put
\[
                \beta=\sum_{i<j} E_{ij}\,db_i\wedge db_j .
\]
This expression is independent of the marking. It restricts to the
positive invariant form of the polarization on each abelian fiber.
The tangents of the sections of constant $b$ are complex and give
a complement to the vertical tangents. Thus $\beta$ is a smooth
semipositive $(1,1)$-form with kernel $\ker db$. We use the Betti
coordinates of relative Manin--Mumford \cite[\S1]{GH} to slice the
Green current along these sections.

Suppose that, after a finite étale cover of a dense open of $S$ if
necessary, there is a dominant generically finite rational map
$q:\mathcal B\dashrightarrow\mathcal X$ over the base. On making
the base change we take the components corresponding to $U$ and $X$.
Assume that on a dense algebraic open of $\mathcal B$ the map is
regular and satisfies
\begin{equation}\label{eq:directiondata}
 \begin{split}
 q_s(a)\text{ is }f_s\text{-preperiodic}
       &\quad\Longleftrightarrow\quad a\text{ is torsion},\\
 q^*T_\Phi&=c\,\beta\qquad(c>0).
 \end{split}
\end{equation}
Here the first equality of loci is tested on complex points and
the second equality is on the total space. For example, these
conditions hold on the diagonal line $\Delta$ of
Section~\ref{sec:relative}, although it moves under $B$.
We verify this in Section~\ref{sec:verification}.

\begin{theorem}\label{directions}
Under \eqref{eq:directiondata}, the following are equivalent.
\begin{enumerate}
\item The $\Psi$-preperiodic points are Zariski dense in $\mathcal U$.
\item $\operatorname{rank}_\Psi(\mathcal U)=r_{\rm pp}(\mathcal U)$.
\end{enumerate}
The two possible ranks are $h$ and $h+1$. At rank $h$, density
holds precisely when $U$ has dense preperiodic points over $K$.
At rank $h+1$, density always holds.

Suppose also that $X$ is equivariantly special. If the
preperiodic points of $U$ over $K$ are not Zariski dense, then
\[
           r_{\rm pp}(\mathcal U)=r_{\rm eq}(\mathcal U)=h+1 .
\]
In particular, Conjecture~\ref{relativeeq} holds in this case.
If $U$ has dense preperiodic points, Conjecture~\ref{relativeeq}
for $\mathcal U$ is equivalent to Conjecture~\ref{absoluteeq}
for $U$.
\end{theorem}

{\ESedit The directions contribute $h$ to the rank. For a full cone
the last coordinate contributes one more, even over a point.
When the projection is generically finite, we must detect
this extra contribution in the variation with the parameters.}

\subsection*{Restricting the Green current to a direction}
In the notation of Section~\ref{sec:relative}, use the escape rates
of the two homogeneous lifts. On $W\ne0$ put
\[
 u=G_H(W,z)-G_B(W),\qquad
 T=T_\Psi,\qquad T_0=\pi^*T_\Phi ,
\]
suppressing $s$ and using $\pi$ also for the projection over $S$.
The difference is independent of the choice of projective frame.
It is continuous and nonnegative. Along a given orbit write
$(W_j,z_j)=H_s^j(W,z)$ in homogeneous coordinates. Then
\[
 u=\lim_{j\to\infty}d^{-j}\log^+\frac{|z_j|}{\|W_j\|}.
\]
In particular $u=0$ if the ratios are bounded. Conversely, whenever
the ratio is sufficiently large the next ratio is at least a positive
constant times its $d$th power, by monicity. The constants are uniform
on compact parameter sets. Once the ratio exceeds a sufficiently
large threshold the limit is positive. Thus $\{u>0\}$ is precisely
the basin of $o$ off $o$.

As in \eqref{eq:slice}, $G_H$ is pluriharmonic on this basin.
Applying $dd^c$ to $uT=0$ gives $T^2=T\wedge T_0$, whence
\begin{equation}\label{eq:highslice}
                  T^{j+1}=T\wedge T_0^j\qquad (j\ge0).
\end{equation}
The proof applies after pullback to a smooth variety, using continuous
local potentials throughout.

Choose a component of the fiber product of $\mathcal U$ off the
vertex with the domain of $q$ over $\mathcal X$ dominating both
factors. Such a component exists by taking a component over the
generic point of $\mathcal X$. On a smooth dense open $D$ the
map to $\mathcal U$ is étale onto an open and the map to
$\mathcal B$ is smooth, by generic smoothness. We use the same
symbols for the forms, potentials and Betti coordinates on $D$.
A point of $D$ is called preperiodic if its image in $\mathcal U$
{\ESedit is preperiodic. To test density on $D$, restrict to an open
where the generically finite map is finite and surjective.
To test rank, use the fact that products with continuous
potentials give no mass to the excluded algebraic sets, as in
Proposition~\ref{genericrank}. For the preliminary base change
we may take a Galois cover. Its deck transformations permute
the components over $\mathcal U$ transitively and preserve
both the pulled-back current and the preperiodic locus.
It therefore suffices to work on the chosen component.}

\begin{lemma}\label{bettilocal}
The Green rank on $\mathcal U$ is at most $h+1$. On any submersion
chart of $b$ in $D$, the current $T^{h+1}$ vanishes precisely when
$T$ restricts to zero on every local fiber of $b$.
If $T^{h+1}$ is nonzero on the chart, some fiber with rational
Betti coordinates has nonzero restriction.
\end{lemma}
\begin{proof}
The form $T_0=c\beta$ has rank $h$, so \eqref{eq:highslice}
gives $T^{h+2}=0$. In a marking, $T_0^h$ is a positive constant
times $b^*d\theta$, where $d\theta$ is Lebesgue measure in the
$2h$ real coordinates. Thus for a smooth test form $\eta$ of
complementary degree supported in the chart,
\[
 \int_D T^{h+1}\wedge\eta =
 c'\int\left(\int_{b^{-1}(\theta)}
             T|_{b^{-1}(\theta)}\wedge\eta|_{b^{-1}(\theta)}
       \right)d\theta,\qquad c'>0.
\]
Indeed one can write $T=dd^cG_H$ locally, transfer $dd^c$ to
$\eta$ and integrate first over the fibers. These fibers are
complex submanifolds, so integration by parts on each gives the
displayed formula.

The inner integrals are continuous in $\theta$. Locally the fibers
are holomorphic graphs over the same polydisc, depending smoothly
on $\theta$, by the period description and smoothness over
$\mathcal B$. Pulling the continuous potential back to these graphs
gives locally uniform convergence as $\theta$ varies. This proves
continuity after transferring $dd^c$ to the test form. The assertions
follow by positivity and density of rational coordinates.
\end{proof}

\subsection*{A polynomial on a torsion direction}
A component $C$ of the inverse image of $\mathcal B[M]$ in $D$
is smooth. Its local branches are fibers of $b$ with rational
coordinates. By \eqref{eq:directiondata} the marked direction is
preperiodic at every point of $C$. There are common integers
$a\ge0$ and $l>0$ giving the equality of directional iterates
at steps $a$ and $a+l$ on $C$. Indeed the countably many closed
loci of these equalities cover $C$, so one of them is all of $C$
by irreducibility over $\C$.

After $a$ steps, choose a local algebraic vector $v$ representing
the periodic direction and write the marked point as $[v:w]$.
With the notation for the last coordinate of an iterate in
Section~\ref{sec:commuting}, the return to the line of $v$ is
\[
 B_s^l(v)=\lambda v,\qquad
 R(z)=P_{l,v}(z)/\lambda .
\]
Here $\lambda$ is a unit on the chart. The polynomial $R$ has
degree $d^l$ and the original point is preperiodic precisely when
$w$ is preperiodic for $R$. Since the intermediate directions
repeat after $l$ steps, the escape criterion above gives
\begin{equation}\label{eq:boundedmark}
 u=0\quad\Longleftrightarrow\quad
 \{R^j(w):j\ge0\}\text{ is bounded}.
\end{equation}
This is a pointwise assertion. In fact the ratios along the return
subsequence are $|R^j(w)|/\|v\|$ after the common preperiod, and
an unbounded ratio tends to infinity along the entire orbit.

\begin{lemma}\label{passivemark}
If $T|_C=0$ and $C$ contains a preperiodic point, then two distinct
iterates of the marked point agree throughout $C$.
\end{lemma}
\begin{proof}
As $T_0|_C=0$, the function $u|_C$ is nonnegative pluriharmonic.
It vanishes at the given point, hence everywhere. We explain why
boundedness in \eqref{eq:boundedmark} implies the required algebraic
relation.

Work on an affine neighborhood of the given point. After a finite
cover and an affine change of the last coordinate, write the return
polynomial and mark as
\[
             R(z)=z^e+\sum_{i=0}^{e-2} a_i z^i,\qquad w .
\]
One adjoins an $(e-1)$st root of the invertible leading coefficient
and translates to remove the term of degree $e-1$. Thus the change
is regular over the given point. Take an irreducible component
dominating the neighborhood. On it all the iterates satisfy the
pointwise escape bound
\[
             |R^j(w)|\le 2\bigl(1+\textstyle\sum_i|a_i|\bigr).
\]
If the coefficients are constant, the regular function $w$ is
bounded and therefore constant, since a nonconstant regular function
has cofinite image. The relation at the given point then suffices.

Suppose some $a_i$ varies and no two iterates agree identically.
Choose a smooth point where $da_i\ne0$ outside the countably many
proper loci of equality of iterates. Cut by hyperplanes through this
point to obtain an irreducible curve along which $a_i$ varies.
On the smooth projective model of this curve the escape bound
gives
\[
             \operatorname{div}_\infty(R^j(w))\le \sum_i\operatorname{div}_\infty(a_i)
             \qquad(j\ge0).
\]
{\ESedit Thus the canonical height of $w$}
over the function field of the curve is zero. Two affine-conjugate
monic centered polynomials of degree $e$ differ by a scaling by
an $(e-1)$st root of unity. Thus $R$ on this curve cannot be
conjugated to a constant polynomial. By Benedetto's theorem
{\ESedit \cite[Theorem~A]{Ben} the mark is preperiodic on the curve,
contradicting the choice of the point. Thus two iterates
agree identically on the dominating component of the finite
cover. The corresponding relation for the original marked point
descends to the neighborhood and extends over $C$ by closedness.}
\end{proof}

\begin{lemma}\label{activemark}
If $T|_C$ is nonzero on an analytic open of $C$, then this open
contains a preperiodic point.
\end{lemma}
\begin{proof}
Choose a point of the support in the open and use the local return
polynomial above. On $C$ one has $dd^cu=T|_C$. Every ball about
the chosen point meets both $\{u>0\}$ and $\{u=0\}$, since $u$
is pluriharmonic on the former and zero on the latter.
Two distinct finite repelling periodic points of the return
polynomial at the center exist by \cite[Theorem~14.1]{Mil}.
Continue them holomorphically on a smaller coordinate ball by
the implicit function theorem.

If there were no preperiodic mark on this ball, every $R^j(w)$
would omit both periodic points. A holomorphically varying affine
change sends the two points to $0,1$. Restrict to the disc cut out
by a complex line through a parameter with $u>0$ and one with $u=0$.
By Montel's theorem the transformed iterates form a normal family
there. A subsequential limit as $j\to\infty$ must be identically
infinite, since the iterates tend to infinity on the open escaping
set. This contradicts boundedness at the second parameter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{directions}]
First $X$ has dense preperiodic points over $K$. Indeed, torsion
points are dense on $\mathcal B_K$. Each one in the domain of
\eqref{eq:directiondata} spreads to a torsion section after a finite
base change, and the countability argument above gives an equality
of iterates on its image. By Proposition~\ref{cones} the cone
over $X$ has dense preperiodic points. It contains $U$, so
Proposition~\ref{genericrank} gives
\[
 h\le\dim U\le\operatorname{rank}_\Psi(\mathcal U)
       \le r_{\rm pp}(\mathcal U)\le h+1 .
\]

At rank $h+1$, every nonempty algebraic open of $D$ has nonzero
$T^{h+1}$, since this current gives no mass to proper algebraic
subsets. By Lemma~\ref{bettilocal} a rational Betti fiber in the
open has nonzero restriction of $T$. Lemma~\ref{activemark} gives a
preperiodic point in the open. Thus the preperiodic points are dense.

At rank $h$ one has $\dim U=h$, so $D\to\mathcal B$ is étale.
Every preperiodic point of $D$ lies over a torsion point by
\eqref{eq:directiondata}. The corresponding component $C$ above
$\mathcal B[M]$ is étale over $S$ and hence dominates $S$.
Lemma~\ref{bettilocal} gives $T|_C=0$, so Lemma~\ref{passivemark}
puts the whole of $C$ in a single equalizer of iterates.
Consequently, if the preperiodic points are dense in $D$, the
equalizers dominating $S$ have dense union. Restricting to the
generic fiber gives density there as well. Indeed a proper closed
set over $\C(S)$ containing this union on the generic fiber would
have a proper closure containing all these dominating components.
Over $K$ the components of the original generic fiber are conjugate,
so density holds on each. Conversely, density on $U$ gives density
in the total space by taking closures. Since $\dim U=h$, density on
$U$ is equivalent to $r_{\rm pp}(\mathcal U)=h$.

Finally, if $X$ is equivariantly special, Corollary~\ref{coneseq}
gives $r_{\rm eq}(\mathcal U)\le h+1$. When $U$ lacks dense
preperiodic points, it is a proper subvariety of the cone and
both minima are $h+1$. When $U$ has dense preperiodic points,
Proposition~\ref{genericrank} gives rank $\dim U$, and
$r_{\rm eq}(\mathcal U)=\dim U$ exactly when $U$ itself is
equivariantly special.
\end{proof}

\subsection*{The rank of a full inverse image}
For a full cone the change in rank can be computed without any
assumption on the space of directions. This complements the
inverse-image formula of Proposition~\ref{cones}.

\begin{prop}\label{conerank}
Let $\widetilde{\mathcal X}$ be the family of cones over an
irreducible family $\mathcal X$ in $S\times\PP^N$, flat and
dominant over $S$. For any monic extension as above,
\[
 \operatorname{rank}_\Psi(\widetilde{\mathcal X})
       =\operatorname{rank}_\Phi(\mathcal X)+1 .
\]
The preperiodic points are dense in the total space of the cone
if and only if they are dense in $\mathcal X$.
\end{prop}
\begin{proof}
Resolve $\mathcal X$ and pull the incidence bundle in
\eqref{eq:graph} back to the resolution. Denote the resulting
projective line bundle by $\rho:\Gamma'\to\mathcal X'$.
It maps properly and birationally to $\widetilde{\mathcal X}$.
Write $T$ and $R$ for the pullbacks of $T_\Psi$ and $T_\Phi$
to $\Gamma'$ and $\mathcal X'$ respectively. Formula
\eqref{eq:highslice} gives
\[
           T^{j+1}=T\wedge\rho^*(R^j),\qquad
           \rho_*(T^{j+1})=R^j .
\]
The first equality extends over the section above the vertex
since neither product charges that section. The second follows
by integration on the fibers, where $T$ has mass one. Both the
projection formula and passage through the resolutions follow by
smooth approximation with locally uniformly convergent potentials
\cite{BT}. In particular $T^{j+1}$ is nonzero exactly when $R^j$
is nonzero. For density, project off the vertex in one direction.
In the other, every line of preperiodic direction is preperiodic,
and its preperiodic points are dense by Proposition~\ref{eqdensity}.
The union of these lines is dense when their directions are dense.
\end{proof}

\section{Subvarieties of the plane in the counterexample family}\label{sec:verification}

{\ESedit For the family $H_t$ of Section~\ref{sec:relative}, the
directions in the plane $\Lambda$ form the line $\Delta$.
Every irreducible curve in $\Lambda$ is either a full line
over one direction or projects dominantly to $\Delta$. We
first determine which curves contain infinitely many preperiodic
points over the function field. We then use the rank criterion
to study the points acquired upon specialization.}

\begin{theorem}\label{absplane}
Let $k$ be an algebraically closed extension of $\C$ and
$K=\overline{k(t)}$, with $t$ transcendental over $k$. For an
irreducible closed subvariety $V$ of $\Lambda_K$ the following
are equivalent.
\begin{enumerate}
\item The $H_t$-preperiodic points are dense in $V$.
\item $V$ belongs to $\mathscr E(\PP^N_K,H_t)$.
\item $V$ is a preperiodic point, the line joining the vertex
to a torsion direction, or the whole plane $\Lambda_K$.
\end{enumerate}
{\ESedit Every irreducible curve} in the plane dominating $\Delta_K$ contains only
finitely many preperiodic points.
\end{theorem}

The extra constants in $k$ will allow the equation of the curve
to depend on parameters independent of $t$. For the moving line
$tz=y$ we used the pole at zero. For an arbitrary curve, cancellation
at infinity is the issue.

\subsection*{Escape at infinity}
In the chart $w=(u,1)$ let $p_j(u),q_j(u)$ be the first
entries of $D^{mj}(w)$ and $C^{mj}(w)$ respectively. Write the last term in
\eqref{eq:fiberrec} as
\[
 L_t(B^jW(w))=t\,l_j(u)+b_j(u),\qquad l_j=p_j^d+q_j^d.
\]
The argument uses the fact that the number of simple zeros
of $l_j$ tends to infinity. If an algebraic choice of the last
coordinate cancelled the pole of $t$ at every step, a fixed
finite cover of the direction line would have to ramify over
all these zeros.

\begin{lemma}\label{relativeescape}
With $k,t$ as in Theorem~\ref{absplane} and $u$ transcendental
over $k(t)$, let $z_0$ be algebraic over $k(u,t)$. For $j\ge0$, put
$z_{j+1}=z_j^d+t\,l_j+b_j$. At every place over $t=\infty$
trivial on $k(u)$, normalized by $v(t)=-1$, there exists $j$ with
$v(z_j)<-1/d$. This holds at a common index $J$ for all
places of $k(u,t,z_0)$ above infinity. For all but finitely many
$u_0\in k$ the same bound at $J$ holds at every place over
infinity for every root of the primitive equation of $z_0$
specialized at $u=u_0$.
\end{lemma}
\begin{proof}
For $j\ge1$ the rational function $p_j/q_j$ has degree
$D_j=d^j-1$. Indeed the two degree-$d^j$ forms have common
zero only at $u=0$, simple in both. A point on $E$ mapping to
$(0,0)$ under both isogenies differs from $(0,0)$ by a point
in both kernels, hence is $(0,0)$ by coprimality. Both
isogenies fix $(0,0)$ and the induced maps have local degree
one at zero. At infinity the ratio is one. Above the $d$
roots of $-1$ there are at least
\[
 dD_j-2(2D_j-2)=(d-4)D_j+4
\]
simple points, by Riemann--Hurwitz, since a ramified point
of index $e$ uses at most $2(e-1)$ sheets. At most one of these points is
zero, and none is infinity.
The remaining points are simple zeros of $l_j$ away from zero.

If $v(z_j)\ge-1/d$ for every $j$, cancellation at each step
forces equality and the residue of $z_j^d/t$ is $-l_j$.
In particular the residue field contains a $d$th root of
$l_j/l_0$ for every $j$, by taking residues of $z_j/z_0$.
Since $l_0=2u^d$, the divisor of $l_j/l_0$ has multiplicity
one at each of the simple zeros just counted. Adjoining its
$d$th root forces ramification at every such place. The residue
field is a fixed finite extension of $k(u)$ and has only
finitely many ramified places, a contradiction.

Once the strict inequality holds the valuation is multiplied
by $d$ at every step, so a common $J$ exists. Put $h=t/z_J^d$.
All conjugates of $h$ have positive valuation at infinity, so
its monic minimal polynomial of degree $a$ over $k(u,t)$ has
all nonleading coefficients vanishing there. This persists
for all but finitely many specializations of $u$, by comparing
degrees in $t$ in each numerator and denominator.

Substitute $h=t/z_J^d$ and multiply the relation by $z_J^{da}$.
The result, viewed as a polynomial in $z_0$ over $k(u,t)$, is
divisible by its primitive minimal equation. This divisibility
persists over $k(t)$ outside finitely many $u_0$, by clearing
denominators. On any specialized branch $z_J$ cannot vanish
identically, since that would leave $t^a=0$. Thus $t/z_J^d$
satisfies the specialized monic equation and has positive
valuation at infinity, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{absplane}]
By Proposition~\ref{eqdensity}, (2) implies (1). A torsion direction
is preperiodic, so the line above it is preperiodic by
Proposition~\ref{cones}. The plane belongs to $\mathscr E$ by the
argument in Section~\ref{sec:relativeeq}, which works over $K$.
Together with (S1) this proves (3) implies (2).

For the remaining implication, the projection of a preperiodic point
other than the vertex has torsion direction. All these directions
are constant, since the torsion of the fixed elliptic curve $E$
is defined over $\C$. Hence a line of nontorsion direction has
only the vertex as a preperiodic point.

Let $V$ be a curve dominating $\Delta_K$. Write its generic point
as $[W(u,1):z_0]$, with $z_0$ algebraic over $k(u,t)$.
For all but finitely many $u_0\in k$, any point of $V$ above
$u_0$ in this chart specializes the polynomial relation of
Lemma~\ref{relativeescape}. Indeed the primitive equation for
$z_0$ over $k(u,t)$ vanishes on the chart of $V$, even if it
factors over $K(u)$. At every place over infinity the specialized
last coordinate therefore satisfies $v(z_J)<-1/d$. The valuations
of its successive iterates tend to $-\infty$. The other coordinates
are in $k$ and never vanish simultaneously, so two projective
iterates could coincide only up to a scalar of valuation zero.
After step $J$ the valuations decrease strictly, ruling out a
finite orbit. The remaining directions, including infinity, meet
$V$ in finite sets away from the vertex since $V$ contains no
whole line. This proves the finiteness assertion and (1) implies (3).
\end{proof}

\subsection*{The relative classification}
Let $S$ be smooth, irreducible and complex quasi-projective, and
let $t:S\to\G_m$ be nonconstant. Denote the family with fiber maps
$H_{t(s)}$ by $\Phi$. A direction over $K=\overline{\C(S)}$ is
\emph{fixed} if it belongs to $\PP^1(\C)$ and \emph{varying}
otherwise. Write $N=2m+2$ as in Section~\ref{sec:relative}.

\begin{theorem}\label{verification}
Let $\mathcal X\subseteq S\times\Lambda$ be irreducible, closed,
flat and dominant over $S$, of positive relative dimension.
Then $r_{\rm pp}(\mathcal X)=r_{\rm eq}(\mathcal X)$, and both
Question~\ref{ppq} and Conjecture~\ref{relativeeq} have an
affirmative answer for $\mathcal X$. The table gives the ranks
and dimensions according to any irreducible component of
$\mathcal X_K$. The last column refers to density of preperiodic
points in the total space.
\begin{center}
\normalfont\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccc@{}}
\toprule
Component over $K$ & Green rank & $r_{\rm pp}=r_{\rm eq}$ &
$r_{\Phi,\mathcal X}$ & Dense?\\
\midrule
Plane & $2$ & $2$ & $N$ & yes\\
Curve dominating $\Delta_K$ & $2$ & $2$ & $N$ & yes\\
Line of varying direction & $2$ & $2$ & $N$ & yes\\
Line of fixed torsion direction & $1$ & $1$ & $1$ & yes\\
Line of fixed nontorsion direction & $1$ & $2$ & $N$ & no\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Choose a transcendence basis $t,\mathbf c$ of $\C(S)$ over $\C$
and let $k$ be the algebraic closure of $\C(\mathbf c)$ inside
$K$. Then $K=\overline{k(t)}$. The components over $K$ are
conjugate and fall in the same row of the table. We may pass to
a finite étale cover of a dense open to choose one of them, say
$X$. The rank and total density are unchanged, as in
Section~\ref{sec:directions}. For the minima, Theorem~\ref{absplane}
already gives all entries. Indeed the plane is available in both
minima, and the only irreducible curve containing a given curve
is the curve itself.

\smallskip\noindent\emph{The measure on the direction line.}
We verify \eqref{eq:directiondata} for the map $E\to\Delta$ given
by the $x$-coordinate followed by $[w]\mapsto[W(w)]$.
The torsion assertion was proved in Section~\ref{sec:relative}.
For the current, let $J$ act by $C$ in every block. It preserves
$\Delta$ and commutes with $B$. The Green currents of $J$ and
$B$ agree. Indeed, commuting $B^*$ through the normalized pullbacks
defining $T_J$ gives $B^*T_J=dT_J$, since $B^*\omega_{\rm FS}
-d\omega_{\rm FS}$ has a bounded potential. Thus $T_J=T_B$ by
normalized pullback, as $T_J-\omega_{\rm FS}$ also has a bounded
potential. Restricting to $\Delta$ gives the Green measure of the
map induced by $C$. Its pullback to $E$ is the invariant form of
mass two. To see this, pull back the normalized iterates to $E$
and replace $x^*\omega_{\rm FS}$ by that form. The two differ by
$dd^c$ of a bounded function and $[\pi]^*$ multiplies the invariant
form by five. This proves the current identity, also after taking
the product with $S$.

\smallskip\noindent\emph{Full lines and the plane.}
For the plane, density on the generic fiber and
Proposition~\ref{genericrank} give density and rank two.
For a line of one direction, the direction itself is a section
after the base change. The rank on the section is zero if it is
constant and one otherwise, by the measure just computed and
generic smoothness. A varying direction meets the torsion directions
on a dense set of parameters, since every nonempty algebraic open
has image containing an open of the direction line. For a fixed
direction this happens exactly in the torsion case. Apply
Proposition~\ref{conerank} to the section to get the ranks and
density assertions for these lines.

\smallskip\noindent\emph{Curves dominating the direction line.}
We show that every nonempty algebraic open of $\mathcal X$ contains
a preperiodic point. In the chart $w=(u,1)$ the map to $(u,t)$
is dominant because $u$ varies on the generic curve. Inside the
given open take an irreducible surface generically finite over
$(u,t)$, by taking the closure there of a closed point of the
generic fiber of this map. Its last coordinate $z_0$ is algebraic
over $\C(u,t)$. Shrink the surface so that it is finite and
surjective over an open of the $(u,t)$-plane.

Choose a finite torsion direction $u_0$ outside the exceptional
set of Lemma~\ref{relativeescape} for this equation and such that
the open meets $u=u_0$. Only finitely many values have been excluded.
Take a component above this slice dominating the $t$-line. On its
smooth projective model the pole orders of $z_j$ over infinity
eventually grow by a factor $d$ at each step. Lemma~\ref{relspecialize}
gives infinitely many preperiodic specializations. Only finitely
many points were added in completing the curve, so some specialization
lies in the prescribed open. Theorem~\ref{directions} now gives
rank two, since the minimum is two.

{\ESedit \smallskip\noindent\emph{The original relative special dimension.}
The fixed torsion line is preperiodic, so its relative special
dimension is one. In every other case the forward images of
$X$ have dense union in $\PP^N_K$. For the plane this follows
from Section~\ref{sec:relative}. For a curve dominating
$\Delta_K$, apply Lemmas~\ref{relativeescape} and~\ref{densecurve}
over $k$. For a line of nontorsion direction $[w]$, including
every varying direction, Proposition~\ref{blocks} gives a dense
$B$-orbit of $[W(w)]$. By Proposition~\ref{cones} the images
are the full lines over this orbit.

Since $t$ remains transcendental, Proposition~\ref{central}
applies over $K$. As in Section~\ref{sec:relative}, the dense
union forces the periodic ambient variety to be $\PP^N_K$.
The auxiliary map then shares an iterate with $H_t$, so any
special family containing $\mathcal X$ has relative dimension $N$.}
\end{proof}

\Needspace{7\baselineskip}

\end{document}